\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]
\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}

\DeclareMathOperator{\diag}{diag}
\newcommand{\go}[2]{\hyperref[#1]{#2\,\ref*{#1}}}
\newcommand{\proofat}[1]{\hyperref[#1]{proof}}

\title[Kochen--Specker colourings of rational directions]{Kochen--Specker colourings of rational directions\\ in every dimension from four on}
\author{Eren Ercan}\email{eren321@gmail.com}
\date{27 December 2026}
\hypersetup{pdftitle={Kochen--Specker colourings of rational directions in every dimension from four on}}
\hypersetup{pdftitle={Kochen-Specker colourings of rational directions in every dimension from four on},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
We answer Question 2 of Cortez, Morales and Reyes in every
dimension $d\ge4$. Restrict rational directions by allowing only
specified prime factors of the primitive squared length.
In dimensions six through nine a Kochen--Specker colouring exists
if and only if every allowed prime is one modulo four. From
dimension ten on, any single prime gives an obstruction.
In four and five dimensions the criterion of Cortez, Morales and
Reyes excludes just the prime two. In every positive case $d$
colours suffice.

For unit vectors over any proper overring of the integers in the
rationals, the first obstruction occurs in dimension six if
a half is present and ten otherwise. In the latter case there are
exactly $1296$ Kochen--Specker colourings in dimension six,
all determined modulo four. This rigidity forces a contradiction
when a prime congruent to three modulo four is admitted as a
squared length. We classify all choices in dimensions six to
nine after removing isolated rays. In dimension seven only
$105$ of the $1225$ binary assignments on unit rays extend to a
proper seven-colouring. We also determine when the parity colouring
in dimension three extends to the prime support of $6p$.
\end{abstract}
\maketitle
{\small\tableofcontents}
\par\medskip
\noindent{\large\bfseries Results and proofs}\par\smallskip
{\small\setlength{\tabcolsep}{4pt}
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}Xp{.165\linewidth}@{}}
\toprule
\textbf{Input}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
Restricted directions, $d\ge4$ & Complete prime criterion in Theorem~\ref{main:support}. The last case is dimension six &\go{thm:finalsix}{Thm.}\\
All choices, $6\le d\le9$ & Counts, congruences and extension to a colour class &\go{thm:partitions}{Thm.}\\
Rational subrings & Sharp dimensions six and ten, with a uniform bound on bases &\go{thm:every}{Thm.}\\
An arbitrary odd prime & Moving shared rays to denominators supported at that prime &\go{lem:reflect}{Lem.}\\
Directions in $7\le d\le9$ & Colourable iff every allowed prime is $1\bmod4$ &\go{thm:sevenhigh}{Thm.}\\
Odd denominators & Nine colours in dimension nine and a contradiction with fifths in ten &\go{thm:nine}{Thm.}\\
Integer radius $n\ge2$ & Obstruction in dimension $32$, also with bases alone at radius $n^2$ &\go{main:radius}{Thm.}\\
Prime $p>3$ outside $5\bmod24$ & A colouring of $S_3(6p)$ &\go{thm:seven}{Thm.}\\
$p\equiv5\bmod24$ & No extension of the parity rule on class one &\go{prop:norm}{Thm.}\\
Arbitrary finite prime support & A finite test for a family of congruence colourings &\go{thm:test}{Prop.}\\
\bottomrule
\end{tabularx}}
\medskip
\section{Which primes allow a colouring?}
Represent a rational direction by a primitive integer vector $v$.
Let $S_d(N)$ consist of those directions in dimension $d$ for
which every prime factor of $v\cdot v$ divides $N$. A
\emph{Kochen--Specker colouring}, or KS colouring, selects one
direction from each orthogonal basis and never selects two
perpendicular directions. Requiring one selection on each basis
alone is the \emph{basis rule}.

\begin{maintheorem}\label{main:support}
For $d\ge4$ and $N\ge1$, the following table gives the complete
criterion for $S_d(N)$ to admit a KS colouring. In every positive
case the orthogonality graph has chromatic number $d$.
\[
\begin{array}{cl}
\toprule
 d&\text{Condition on }N\\
\midrule
 4,5 & N\text{ odd}\\
 6,7,8,9&\text{Every prime divisor is }1\bmod4\\
 d\ge10&N=1\\
\bottomrule
\end{array}
\]
\end{maintheorem}
This answers \cite[Question~2]{CMR} from dimension four on.
Cortez, Morales and Reyes proved the first row for KS colourings
and the obstructions at two and three. The primes $3\bmod4$
give an infinite divisibility antichain already in dimension six.
Ten is the least dimension in which every prime gives an obstruction.

Requiring each direction to have a unit representative in a
specified ring changes the threshold.
\begin{maintheorem}\label{main:ring}
For a ring $\Z\subsetneq R\subseteq\Q$, the first dimension in which the basis rule fails
on unit vectors is six when $1/2\in R$ and ten when $1/2\notin R$.
In each smaller dimension $d$ the orthogonality graph has chromatic
number $d$. Over $\Z$ only the coordinate axes occur.
\end{maintheorem}
For example $\Z[1/7]$ gives nine colours on unit vectors in
dimension nine. Adjoining directions of squared length seven
already excludes KS in dimension six. Theorem~\ref{thm:unitcount}
classifies the unit colourings in dimension six. For the full
counts see Theorem~\ref{thm:partitions}.
\newpage
The rational threshold was announced by Ovchinnikov, Okunev and
Mushtari \cite[\S1.1]{HKSS}. The obstruction of Mushtari
\cite[Proposition~2]{Mus} needs only halves. For odd denominators
we first construct an obstruction using fifths. The hard step
is to move that obstruction to the ring $\Z[1/p]$ for an
\emph{arbitrary} odd prime $p$. Strong approximation moves the
bases individually. The difficulty is to preserve a common
outcome when two bases move separately. Figure~\ref{fig:ring}
shows the local construction used to do this.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\z/\txt/\cl in {0/1.1/{1}/PaleOchre,1.22/4.37/{4}/PaleBlue,4.49/7.64/{4}/PaleTeal,7.76/8.86/{1}/PaleOchre}{
 \fill[\cl,rounded corners=2pt] (\x,-2.54) rectangle (\z,-.02);
 \node[text=Ink] at ({(\x+\z)/2},.3) {$\txt$};}
\foreach \i/\a/\b/\c/\d/\e in {1/x/a/X/0/0,2/y/b/0/Y/0,3/z/1/0/0/0,4/w/0/U/V/h}{
 \node[text=Ink] at (-.45,{.12-.59*\i}) {$\a$};
 \foreach \x/\t in {.55/\b,2.79/\c,6.07/\d,8.31/\e}
  \node at (\x,{.12-.59*\i}) {$\t$};}
\draw[thick,Ink!45] (-.79,-1.36)--(8.86,-1.36);
\draw[<->,thick,Rust] (9.2,-1.62) to[bend left=48] (9.2,-2.23);
\node[anchor=west,text=Rust] at (9.7,-1.93) {$s_{z-w}$};
\node[anchor=west,text=Ink] at (9.46,-.46) {$X\cdot U=a$};
\node[anchor=west,text=Ink] at (9.46,-1.06) {$Y\cdot V=b$};
\node[anchor=west,text=Blue] at (-.78,-3.06) {$x,y$ selected $\Longrightarrow z$ selected};
\node[anchor=west,text=Teal] at (5.59,-3.06) {$s_{z-w}(x,y,z)=(x,y,w)$};
\end{tikzpicture}
\caption{Four unit vectors in ten coordinates. Outside the first
position the supports of $x$ and $y$ are disjoint, so selecting
both rules out all axes but $z$. Reflection in $z-w$ fixes $x,y$
and exchanges $z,w$. It forces $w$ as well, although $z\perp w$.
The two blocks of size four make the construction possible with
denominators supported on any one odd prime.}\label{fig:ring}
\end{figure}
\newpage
In $\Z[1/p]$ we allow arbitrary powers of $p$ as denominators.
With a prescribed common denominator the following bound works.
Write $T_d(n)$ for the lines through integer vectors of length $n$.
\begin{maintheorem}\label{main:radius}
For $d\ge32$ and every integer $n\ge2$, $T_d(n)$ has no KS colouring.
Even the basis rule is impossible on $T_d(n^2)$.
\end{maintheorem}

For this bound we build an orthogonal matrix in which every nonzero
entry of the first row reappears up to sign in two of the next three
rows of the same column. Suppose the first axis is chosen. A basis
made from this matrix must have a chosen column meeting the first row.
We learn a second coordinate of that column, equal up to sign to its
first. Three such observations suffice to exclude every column of a
fourth basis. Figure~\ref{fig:four} shows how to keep the unwanted
entries out of the inner products.
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\t in {0/{0},1.13/{*},2.6/{P_1},4.27/{P_2},5.94/{P_3},8.2/{U},11.0/{V}}{
\node[font=\small\bfseries,text=Ink] at (\x,0) {$\t$};}
\foreach \j/\x in {1/2.6,2/4.27,3/5.94}{
 \fill[PaleTeal,rounded corners=2pt] (\x-.7,-3.27) rectangle (\x+.7,-.35);
 \node[anchor=east] at (-.45,-.68*\j) {$v_\j$};
 \node[text=Blue] at (0,-.68*\j) {$1$};
 \node at (1.13,-.68*\j) {$\bullet$};
 \draw[Teal,thick,->] (\x,-.68*\j-.23) -- (\x,-2.66);
 \node[text=Teal] at (\x,-.68*\j) {$\sigma_\j$};
 \node[text=Teal] at (\x,-2.99) {$w_\j$};
 \fill[PaleBlue,rounded corners=2pt] (7.05,-.68*\j-.24) rectangle (9.35,-.68*\j+.24);
 \node[text=Blue] at (8.2,-.68*\j) {$12$ entries};
}
\draw[Ink!45] (-1.12,-2.48)--(12.15,-2.48);
\node[anchor=east] at (-.45,-2.99) {$w$};
\node[text=Blue] at (0,-2.99) {$1$};
\fill[PaleRust,rounded corners=2pt] (9.85,-3.23) rectangle (12.15,-2.75);
\node[text=Rust] at (11,-2.99) {$12$ entries};
\node[text=Ink] at (5.7,-3.92)
{$\displaystyle w_j=-\sigma_j\quad\Longrightarrow\quad v_j\cdot w=1+\sigma_j w_j=0$};
\end{tikzpicture}
\caption{The $32$ coordinates are two singletons, three pairs and two
blocks of size $12$. Each $v_j$ uses its own pair $P_j$. After scaling
the first entry to one, mark one entry $\sigma_j=\pm1$ in that pair.
The last basis uses only the marked positions and the block $V$
besides coordinate zero. One of the three marked entries cancels
the first term. Blank blocks are zero.}\label{fig:four}
\end{figure}

\subsection*{Two questions of Cortez, Morales and Reyes}
The
projection onto such a line has entries in $\Z[1/N]$. Conversely,
for a primitive vector the common denominator of the projection
is its squared length.

Cortez, Morales and Reyes proved uncolourability for $2\mid N$
in dimensions at least four and for $3\mid N$ in dimensions at least
six. In dimensions four and five odd $N$ always gives a colouring
\cite[Theorem 5 and Corollary 7]{CMR}. They ask at the end of their
paper whether some fixed dimension has infinitely many pairwise
incomparable squarefree $N$ giving uncolourability, and whether every
$N\ge2$ gives uncolourability in some dimension.
\begin{corollary}\label{cor:rings}
In every dimension $d\ge10$, $S_d(N)$ is KS colourable exactly for
$N=1$. For every subring $\Z\subsetneq R\subseteq\Q$ the unit vectors
in $R^d$ violate the basis rule. In particular all primes work in
the same dimension.
\end{corollary}
\begin{proof}
For $d\ge32$ use $T_d(N)\subseteq S_d(N)$. A reduced fraction in $R$ with denominator
$n>1$ gives $1/n\in R$ by B\'ezout. Divide the radius-$n^2$ vectors
by $n^2$. For $10\le d<32$ use Theorem~\ref{thm:every} below.
\end{proof}

\section{Four bases after the coordinate basis}\label{proof:rad}
Here is the matrix construction. We can work with any prime $p\mid n$
and multiply the resulting vectors by $n/p$. For $p\ge5$ put $r=2$.
Then $(p^2-16)/3$ is a positive integer congruent to $3\bmod8$.
By the three-square theorem there exist integers $a,b,c$ with
\[
                  p^2=3(a^2+b^2+c^2)+4r^2 .
\]
For $p=3$ take $(a,b,c,r)=(1,1,1,0)$ and for $p=2$ take $(0,0,0,1)$.
Set
\[
 C=\begin{pmatrix}
 0&-1&-1&-1\\1&0&-1&1\\1&1&0&-1\\1&-1&1&0
 \end{pmatrix},\qquad
 H=\begin{pmatrix}
 1&1&1&1\\1&1&-1&-1\\1&-1&-1&1\\1&-1&1&-1
 \end{pmatrix}.
\]
The rows are orthogonal within each matrix, with squared lengths
$3$ and $4$. The choice of signs ensures $CH^{\mathsf t}=HC^{\mathsf t}$.
Let $A$ denote left multiplication by $ai+bj+ck$ on the Hamilton
quaternions in the basis $1,i,j,k$. It is skew and
$AA^{\mathsf t}=(a^2+b^2+c^2)I$. Hence
\[
 W=A\otimes C+r I_4\otimes H,\qquad WW^{\mathsf t}=p^2 I_{16}.
\]
In the first four rows each column is a multiple of a column of
$C$ or $H$. Inspect a column with first entry nonzero and divide it
by that entry. Among the next three entries at least two have absolute
value one, and at least one is $+1$.

\begin{proof}[Proof of Theorem~\ref{main:radius}]
Choose the selected coordinate axis as coordinate zero and reserve
the other $31$ positions of Figure~\ref{fig:four}. Use axes wherever
a basis needs padding. Place $W$ on the rows $(0,*,P_j,U)$, in
that order, for $j=1,2,3$. Every selected column has nonzero first
coordinate by orthogonality to the selected axis otherwise. After
scaling to first entry one it has an entry $\sigma_j=\pm1$ at a
position $i_j\in P_j$, since position $*$ accounts for at most one
of the two repetitions.

Place $W$ on $(0,i_1,i_2,i_3,V)$ and multiply its three rows at
$i_j$ by $-\sigma_j$. Every column meeting row zero, scaled as
before, now has entry $-\sigma_j$ at some $i_j$. Its only possible
overlap with the corresponding selected column is in positions
$0,i_j$. The two columns are perpendicular, which rules it out.
This excludes the whole basis. All choices can be included in
advance, since they range over finitely many coordinates and signs.

For the basis rule alone, every perpendicular pair used above has
at least two common zero positions. Indeed two compared columns
use at most $16+16-2=30$ positions in total, and comparisons
with an axis use at most $17$. Omit two common zeros and put the
two unit columns in a matrix $B$ with $d-2$ rows. They occur in
the symmetric orthogonal matrix
\[
             \begin{pmatrix} I-BB^{\mathsf t}&B\\ B^{\mathsf t}&0\end{pmatrix}.
\]
Its entries have denominators dividing $p^2$, so every exclusion
follows from a basis on the sphere of radius $n^2$.
\end{proof}

\section{The sharp threshold for odd denominators}\label{sec:odd}
For a rational unit vector, requiring an odd common denominator
makes a substantial difference. The reduction modulo two knows
the number of odd coordinates modulo four. In dimension nine
this leaves so few possible supports that one can colour them
all. The step to ten is detected by counting a single orbit of
orthogonal bases.

\begin{theorem}\label{thm:nine}
Let $R$ be any ring between $\Z[1/5]$ and the rationals with odd
denominator, inclusive. The unit vectors in $R^d$ admit a proper
$d$-colouring for $d\le9$. For $d\ge10$ even the basis rule is
impossible. The same statements hold on the integral unit sphere
over $\Z_2$, and on $S_d(N)$ whenever $5\mid N$ and every prime
dividing $N$ is $1\bmod4$.
\end{theorem}
\begin{proof}
For the positive assertion it suffices to colour the primitive
supports of squared length $1\bmod4$ in dimension nine. Unit vectors
with odd denominator and integral dyadic unit vectors have this
property modulo four, as do all the allowed primitive directions.
Two supports with odd intersection cannot be perpendicular.
The only possible sizes are $1,5,9$.

Label the positions cyclically by $\Z/9$. Give a singleton its own
label. Here is one class of five-sets, given by their four-element
complements. Use the seven blocks
\[
       0124,\quad0135,\quad0167,\quad0236,\quad0257,\quad0347,
       \quad0456
\]
and their complements in $\{0,\ldots,7\}$. Assign the corresponding
five-sets colour $8$, and translate the rule cyclically for the
other eight colours. To check the rule, any two of the seven blocks
meet in two positions. Thus the fourteen blocks have even pairwise
intersections and avoid $8$. Their cyclic translates cover all
$\binom94=126$ four-sets once, since the cyclic sequences of four successive
positive gaps, taken up to rotation, are distinct for these fourteen
blocks, and none has a shorter period since the gaps sum to nine.
Consequently five-sets in a class meet oddly, and each contains
the position of its singleton. The full support meets every support
oddly and can use any colour. On restricting to fewer coordinates
there are $d$ colours left since omitted singletons are disjoint
from every remaining support of size one or five.

In dimension ten use all signed vectors with five nonzero entries
$\pm1$ up to sign. Their number is $\binom{10}5\,2^4=4032$.
They contain an orthogonal basis by the following weighing matrix.
Let $A,B$ be circulants with first rows $(1,1,-1,0,0)$ and
$(1,0,1,0,0)$. The pairs of off-zero cyclic autocorrelations at shifts
one and two are $0,-1$ and $0,1$, respectively. Thus
\[
 M=\begin{pmatrix} A&B\\-B^{\mathsf t}&A^{\mathsf t}\end{pmatrix},
 \qquad MM^{\mathsf t}=5 I_{10}.
\]
Apply all signed coordinate permutations to its columns. Each
position in the resulting basis is uniform on the $4032$ lines.
Averaging the basis rule would give exactly $4032/10$ selected
lines, which is impossible. This proves the assertion for directions.

To pass to unit vectors, apply the same block diagonal similarity
with five copies of $\left(\begin{smallmatrix}1&-2\\2&1\end{smallmatrix}\right)$
to the entire configuration, then divide by five. This preserves
all orthogonalities and gives unit vectors with denominator dividing
five. In larger dimension use ten coordinates containing the
selected axis of the coordinate frame, padding with the other axes.
\end{proof}

\section{Moving an obstruction to any odd prime}\label{sec:move}
Why should inverting $17$, for example, give the same obstruction
as inverting five? An orthogonal change of coordinates preserves
inner products, some of which have denominator five. We will move
each basis separately, asking only that two images of the same ray
be close over both $\R$ and $\Q_2$. Seven bases can forbid a
pair of nearly perpendicular rays if they remain independent on
reduction at odd primes. An intermediate frame removes that
proviso.

Fix an odd prime $p$ and write $R=\Z[1/p]$. Closeness below always
refers to the indicated real or dyadic topology. In particular $R$
is dense simultaneously in $\R\times\Z_2$, also with arbitrary
congruences at finitely many other primes different from $p$.
Indeed, for denominator $p^m$ the allowed numerators form an
arithmetic progression with fixed step.

\subsection*{Integral changes of coordinates}
We use strong approximation for spin groups in the form of
\cite[Theorem~2.3]{Strong}. For any nondegenerate rational form
of rank at least five, its spin group is simply connected and
absolutely almost simple, and is noncompact at $p$ since the form
is isotropic there. Thus outside $p$ we can prescribe open
conditions at finitely many places, including infinity, with
integrality at all remaining places. We use two consequences and
include the lattice details because restrictions on denominators
are central here. Recall that the image of the spin group in the
special orthogonal group is the kernel of the spinor norm. On an
even product of reflections the spinor norm is the product of the
squared lengths of their normals modulo squares.

\begin{lemma}\label{lem:approx}
\begin{enumerate}
\item Suppose a rational affine change of coordinates gives a quadric
the equation $Q(x)=m>0$, with $Q$ positive definite in at least
six variables. Assume integral points exist in the original
coordinates at all finite places outside $p$ where integrality
is required. Given local points at a finite set of places outside
$p$ including infinity, a rational point can approximate them
arbitrarily closely while remaining integral at all other finite
places outside $p$.
\item Consider two ordered lists of one or two unit vectors in
$R^n$, $n\ge9$, with the same nonsingular Gram matrix. Assume that
each list remains independent modulo every odd prime other than $p$.
At two suppose that, after separate integral isometries, the lists
are sufficiently close to the same initial coordinate vectors.
An orthogonal matrix over $R$ takes one list to the other.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1) Hasse--Minkowski gives a rational point, since the form
also represents $m$ at $p$. The spin group is transitive on the
quadric locally. Extend a map of vectors to a proper isometry,
then correct the spinor norm on the perpendicular space, of rank
at least five. At finite places this space contains a hyperbolic
plane and represents every nonzero scalar. At infinity the spinor
norm is already trivial. Apply strong approximation to the resulting
open conditions on the group taking the rational point into the
desired neighbourhoods. At almost all primes use the integral
subgroup. This argument also works after a rational affine change
of coordinates, imposing the original lattice conditions at its
finitely many exceptional primes.

For (2) first take a rational proper isometry $g$ by Witt extension.
It can have square spinor norm, since the perpendicular form
represents every positive rational number by Hasse--Minkowski.
At each odd $\ell\ne p$, Witt extension over the residue field
gives an isometry of the reduced lists even if the reduced span is
degenerate. Lift the isometry modulo $\ell$ to an integral one by
successive correction of its Gram matrix. To fit the lists one
further digit at a time, suppose the current images $x_i$ and
targets $y_i$ agree modulo $\ell^m$. Prescribe
\[
         T\bar x_i=\overline{(y_i-x_i)/\ell^m}.
\]
The Gram equations give precisely the skew symmetry conditions
on their span. Extend the resulting alternating form arbitrarily,
using independence, to obtain a skew matrix $T$ over the residue
field. Lift it skew-symmetrically and use the Cayley transform
$(I+\ell^m T/2)(I-\ell^m T/2)^{-1}$. This proves the integral
extension assertion. Its determinant and spinor norm can be corrected
in the perpendicular lattice. Indeed the integral orthogonal group
at an odd prime is generated by reflections of unit norm class
in the sense of valuation, since for two vectors of norm one
at least one of their sum and difference has unit norm. Apply
this successively to the columns. The perpendicular lattice reduces
onto the residual perpendicular space by independence, and the
nonsingular part there has dimension at least $n-4$. In particular
it represents every nonzero residue, so reflections there allow
both determinant signs and both unit square classes.

At two, two sufficiently close lists with the stated Gram matrix
can be matched by integral isometries. One may orthogonalize the
lists with the same coefficients and match corresponding vectors
of equal unit norm successively. For nearby vectors $u,v$ use
reflections in $u$ and $(u+v)/2$. They are integral, and the product
tends to the identity. The complementary lattice contains vectors
of squared lengths in each square class of $\Q_2^\times$ with
valuation zero or one. Indeed, after orthogonal projection of the
remaining coordinate vectors it is arbitrarily close to a standard
lattice of rank at least seven. Norms $1,3,5,7$ and $2,6,10,14$
are represented there modulo $16$ by sums of at most seven squares,
and reflections with unit or twice-unit norms are integral. This
again allows both corrections.

The resulting local isometries $g_\ell$ have square spinor norm.
Now $g^{-1}g_\ell$ acts on the perpendicular space with square spinor
norm there, since reflections in that space have the same norms
in the ambient space. Use strong approximation on its spin group
to correct $g$ on the right to be integral everywhere outside
$p$. Only finitely many places require correction. This proves (2).
\end{proof}

\subsection*{The two rays that would both have to be selected}
Call a pair primitive here if it remains independent modulo all odd
primes other than $p$. We need the following implication using only
complete bases.
\begin{lemma}\label{lem:primitive}
In $R^{10}$ let a primitive pair of unit vectors be sufficiently
close at two to two different coordinate vectors, up to an integral
dyadic isometry. If its inner product is sufficiently small over
$\R$ and $\Q_2$, seven bases over $R$ forbid simultaneous selection.
\end{lemma}
\begin{proof}
Write the inner product as $ab$. Fix $a=2^k/p^m$ small at both
places, choosing $k$ and then $m$ large. For a sufficiently small
inner product $b\in R$ is also small at both places. We can take
$b=0$ if needed. Use coordinates in blocks of sizes $1,4,4,1$ and
put
\[
     z=e_1,\qquad x=(a,X,0,0),\qquad y=(b,0,Y,0),\qquad
     |X|^2=1-a^2,\quad |Y|^2=1-b^2.
\]
Choose $X,Y$ primitive away from $p$. To see existence, clear a
power of $p$ from the vectors. Each desired integral squared norm
is positive and odd, and admits a primitive four-square representation.
Indeed Jacobi's count $8\sum_{d\mid n}d$ for odd $n$ gives
$8n\prod_{\ell\mid n}(1+1/\ell)$ primitive representations by
M\"obius inversion. At two the blocks are integral with norms
near one. An integral isometry in each block takes the vector
to its norm's square root times an axis. In fact identify the
block with the quaternions and multiply by the inverse of the
normalized vector, which has integral coordinates.
The model pair thus meets the local requirements of
Lemma~\ref{lem:approx}(2). It suffices to forbid it.

The coordinate basis forces $z$ if both $x,y$ are selected, provided
that all the perpendicularities to the other axes are enforced.
This point matters with the basis rule alone. Complete $x$ to a
basis in the first and second blocks, adjoining all remaining
axes, and do the same for $y$ in the first and third blocks.
These completions exist. The rational perpendicular space in
five coordinates is isometric to the standard four-space by Witt
extension. In it take the perpendicular lattices at all primes
other than $p$ and a standard lattice at $p$. They are unimodular
since the vector splits off a unit summand. Intersecting these
lattices gives an integral unimodular lattice, by the Chinese
remainder theorem. In ranks at most four such a positive lattice
has an orthonormal basis. Minkowski's theorem gives a vector of
squared length below two, which splits off, and induction finishes.
This proves the assertion over $R$. Together the two bases rule
out every axis except $z$, as required.

We now find another unit vector $w\perp z$ with
\[
                     x\cdot w=a,\qquad y\cdot w=b.
\]
Writing $w=(0,U,V,h)$ leaves the affine quadric
\[
       X\cdot U=a,\qquad Y\cdot V=b,\qquad
                 |U|^2+|V|^2+h^2=1 .
\]
After centring, its rank is seven and the right hand side is
$1-a^2/(1-a^2)-b^2/(1-b^2)>0$. At two use the minimum norm
solutions in each block and take the square root near one for
$h$. At an odd prime other than $p$, solve the two linear
conditions modulo that prime. In their common kernel the restricted
form has nonsingular rank at least five. In a nonsingular summand
of this rank complete the square and use a hyperbolic plane to
solve the remaining equation at a smooth point, even for right
hand side zero. Lift by Hensel. Lemma~\ref{lem:approx}(1) now
gives $w$ over $R$ as close as desired to this dyadic solution.

Reflection in $z-w$ is integral over $R$ because $|z-w|^2=2$.
It fixes $x,y$ and interchanges $z,w$. The three reflected bases
therefore force $w$ too. Complete $z,w$ to a seventh basis by
Lemma~\ref{lem:approx}(2) applied to the first and last axes and
this orthonormal pair. The two forced choices contradict each other.
\end{proof}

\subsection*{Removing primitivity}
\begin{lemma}\label{lem:reflect}
In an orthonormal basis over $R$ let $x$ be the first column.
If a unit vector $y$ is close enough to the second column at both
places, at most $71$ bases over $R$ forbid selecting $x,y$ together.
\end{lemma}
\begin{proof}
Take the given columns as coordinates. Write $t=y_1$.
Choose $c\in R$, $0<c<1$, close to one at both places, with
$c\equiv1$ at all odd primes other than $p$ dividing $1-t^2$.
Write $A=1-2c^2$ and choose $c$ close enough that $A\ne0,\pm t$.
We seek a reflection $H=I-2uu^{\mathsf t}$ with
$u=(c,v)$, $|v|^2=1-c^2$. The columns $h_i$ then satisfy
\[
       h_1=(A,-2cv),\qquad e_1\cdot h_i=-2cv_{i-1}\quad(i>1).
\]
At the real place $H$ is close to a sign change in the first
coordinate. Require the same at two, by taking $v$ small there.
This is possible locally since $1-c^2$ is divisible by an arbitrarily
large power of two and four squares represent every dyadic integer
by Lagrange's theorem and compactness.

Require the ten pairs $(h_1,y)$ and $(e_1,h_i)$, $i>1$, to be
primitive. At any odd prime $\ell\ne p$ a dependence of unit vectors
is an equality up to sign. If $h_1=\pm y$ on reduction then
$A=\pm t$ there. If some $h_i=\pm e_1$, then $A=0$ by orthogonality.
Thus only finitely many primes need attention. At these primes $c$
is nonzero on reduction, by the congruences imposed when $t^2=1$.
The first bad equality forbids at most two vectors $v$ modulo
$\ell$. For the second, $h_1$ need not be prescribed explicitly.
Since $H$ is a symmetric involution, $h_i=\pm e_1$ forces
$h_1=\pm e_i$. Thus at most eighteen further vectors are forbidden.
In nine variables there are more than twenty smooth solutions of
the norm equation even over $\F_3$. Put one coordinate of a
hyperbolic pair equal to one, choose seven others freely and solve
for its partner. Lift allowed solutions and apply
Lemma~\ref{lem:approx}(1) to the nine-variable sphere, using the
same local solvability at the remaining odd primes.

Selecting $e_1$ now excludes $h_i$ for all $i>1$ by
Lemma~\ref{lem:primitive}. The basis of $H$ forces $h_1$, and
the same lemma excludes $y$. We used at most $1+10\cdot7$ bases.
\end{proof}

\subsection*{The sharp dimension for each subring}
\begin{theorem}\label{thm:every}
For a unital subring $R\subseteq\Q$, the least dimension with no
KS colouring on its unit vectors is
\[
\begin{array}{c|ccc}
 R&\Z&1/2\in R&R\ne\Z,\quad 1/2\notin R\\ \hline
 \text{least dimension}&\infty&6&10.
\end{array}
\]
The same thresholds hold using only the basis rule, and below
them a proper $d$-colouring exists. For $S_d(N)$ the threshold is
ten if $N>1$ and every prime dividing $N$ is $1\bmod4$.
For arbitrary $N>1$ dimension ten always suffices.
\end{theorem}
\begin{proof}
First let $R=\Z[1/p]$ with $p$ odd. Use the matrix $M$ of
Theorem~\ref{thm:nine}. Let $P$ range over even coordinate
permutations followed by an even number of sign changes.
This group is transitive on the $4032$ signed lines. Parity can
be corrected using unused positions. Consequently the frames
\begin{equation}\label{eq:orbit}
                         M^{-1} P M
\end{equation}
are uncolourable by the same averaging argument, after applying
$M^{-1}$ to all lines. Each is an orthogonal matrix over
$\Z[1/5]$ of determinant one and square spinor norm. Indeed sign
changes are reflections in vectors of norm one and transpositions
use norm two. Conjugation by the similarity rescales every normal
by the same norm factor, which cancels modulo squares since the
number of reflections is even.

These frames can be approximated separately by orthogonal matrices
over $R$ simultaneously at infinity and at two. Lift each target
at the two places to the spin group, use the integral subgroup at
all other primes except $p$, and invoke strong approximation.
In the approximation, occurrences of a given ray need no longer
coincide. Order the occurrences of each original line cyclically.
If an occurrence is selected, every other position in the next
basis is excluded. Indeed in Lemma~\ref{lem:reflect} use that
next basis with the position to be excluded first, and the repeated
position second. Use the selected occurrence from the preceding
basis as $y$, choosing its sign suitably. It is close to the
second column at both places. The basis rule forces the repeated
position. Going round the cycle shows that all occurrences agree,
contradicting \eqref{eq:orbit}.

This argument even bounds the number of bases independently of
$p$. The average incidence vector is uniform in the affine
hyperplane with coordinate sum ten. By Carath\'eodory's theorem
at most $4032$ frames suffice for the same average with positive
weights. Thus at most
$4032(1+10\cdot9\cdot71)$ bases over $R$ suffice. This is a bound
on the number of bases. The exponents of $p$ in their denominators
are not controlled by this argument.

Every subring properly containing the integers contains $1/p$ for
some prime $p$, by B\'ezout. If $1/2$ is absent, all denominators
are odd and the nine-colouring argument of
Theorem~\ref{thm:nine} applies. For $S_d(N)$ take $p\mid N$ and
clear powers of $p$. The lower bound when all primes are $1\bmod4$
again uses the same nine-colouring. Over $\Z$ there are just
coordinate axes.

For clarity we give both halves of the known rational threshold
\cite[\S1.1]{HKSS}, since here we also need its denominator and
complete-basis assertions. Mushtari's four bases
\cite[Proposition~2]{Mus} use only halves. Choose the first axis.
On positions $1,2,3,4$ take both orthogonal bases of signed half-sums
given by the parity of the number of minus signs, padding by the
remaining axes. The two selected rays differ in just one sign up
to reversal. Pick a pair of positions containing this difference.
By permuting positions and changing signs the two selected vectors
therefore restrict on this pair to $(1,1)/2$ and $(1,-1)/2$.
We require that the pair contain the first axis as well, which
is always possible. A half-sum basis on this pair and positions
$5,6$ has every member perpendicular to one of the two selections.
Each such pair extends to a basis over $\Z[1/2]$. On the partition
of the six positions into the common pair and the two disjoint
pairs, write $A_\pm,B_\pm,C_\pm$ for the sum and difference of
the axes of each pair. The two compared vectors use disjoint
members of this orthogonal list of six vectors of squared norm two.
Group the remaining two together, and in each group take the sum
and difference divided by two. This gives the desired completion.
For larger dimensions pad by axes as before, starting in a
coordinate subspace containing the selected axis.

For the positive assertion in dimension five use the Hamilton
division norm $N$ over $\Q_2$, and $w=v_2\circ N$. In the tree of
integral balls for $w$ each vertex has four children, by the residue
field $\F_4$ \cite[Ch.~13]{Voight}. Use stereographic coordinates on $\Q_2\oplus H$,
\[
       x_b=\frac{(N(b)-1,2b)}{1+N(b)},\qquad
       1-x_b\cdot x_c=\frac{2N(b-c)}{(1+N(b))(1+N(c))}.
\]
Use antipodes to take integral parameters, since the opposite
parameter is $-b/N(b)$ for $b\ne0$. Send the pole and all nonunit
integral parameters to the root. A unit parameter goes to its
ball of depth $2r_b$, $r_b=v_2(1+N(b))$. This is independent of
sign since opposite unit parameters differ at level $2r_b$.

Perpendicular rays have labels at distance two. For the root
the other parameter must have $r_c=1$, by the displayed formula
or the equator equation. For two units assume $r_b\le r_c$.
Then $w(b-c)=r_b+r_c-1\le2r_b$, since a larger value would
give $N(b)\equiv N(c)\pmod{2^{r_b+1}}$ by the norm expansion
and $v_2(\operatorname{Trd}u)\ge\lceil w(u)/2\rceil$.
The common ancestor has this depth, proving the distance assertion.
Colour the root arbitrarily. At each odd depth give the four
children the colours other than that of the parent, one each.
This is a proper five-colouring on the even vertices joined at
distance two. Restrict to rational rays. In lower dimensions the
unused axes exclude their own colours. This finishes all cases.
\end{proof}

\section{Primitive triples and congruences}\label{sec:primitive}
In dimension three, orthogonal pairs in $S_3(N)$ are completed by
the cross product. Coshida \cite[Theorem 2.5]{Coshida} proves that
$S_3(6)$ is colourable by constructing a tree for a group of
rotations. We give a congruence proof that also works with many
more allowed primes. Throughout this section $N$ is squarefree
and divisible by six.

Write $m(v)$ for the squarefree part of the squared length of a
primitive vector $v$. In a frame the three classes multiply to a
square, by taking determinants. For odd $m$ exactly one coordinate
is odd if $m\equiv1,5\bmod8$, and all three are odd if
$m\equiv3\bmod8$. The residue $7$ is impossible. For even $m$
there are two odd entries, and we denote the index of the remaining
entry by $k$. These assertions follow by reducing the squares
modulo eight.

In a frame with three odd classes the odd entries are singletons
in distinct positions, by orthogonality modulo two. Otherwise there
are two even classes $s,t$ with the same $k$, and an odd class
$u=st/\gcd(s,t)^2$. Its representative has odd support $\{k\}$
or all three positions. Use the following rules.
\begin{enumerate}
\item For odd class select precisely the vectors with odd support $\{1\}$.
\item For even class with $k\ne1$ select when the two odd entries
agree modulo four.
\item For even class with $k=1$ give the vector a bit $x_s$ depending
only on its class $s$.
\end{enumerate}
In rule 2 the two vectors of even class have opposite tests. Indeed
the products of corresponding odd entries add to zero modulo four.
The choice is independent of the sign of a representative.
Rule 3 therefore has just the requirements
\begin{equation}\label{eq:bits}
             x_s+x_t=\boldsymbol{1}_{u\equiv3\bmod8}.
\end{equation}

\begin{proposition}\label{thm:test}
For even squarefree divisors $s,t$ of $N$ form $u$ as above.
Impose \eqref{eq:bits} precisely for those pairs satisfying the
following test. At each odd prime $\ell\mid st$ let $h$ be the
unique one of $s,t,u$ prime to $\ell$. Require
$\left(\frac{-h}{\ell}\right)=1$. The bit system is necessary
and sufficient for a colouring of the displayed form.
\end{proposition}
\begin{proof}
Scale the three columns
over $\Q$ to lengths squared $s,t,u$. The diagonal form must be
isometric to the sum of three squares. Its Hasse invariant at
$\ell$ is $(-h/\ell)$ by the odd Hilbert symbol formula, since
two of the valuations are one, the third zero and the determinant
is square. This proves the local necessity.

Conversely at every other odd prime the invariant is one. At infinity
the forms are positive definite. Reciprocity gives equality of the
remaining invariant at two, so Hasse--Minkowski gives a rational
isometry. The three resulting columns span a unimodular integral
lattice locally at every prime outside $N$. Keep these lattices
and take the standard ones at primes dividing $N$. They are standard
at almost every prime. Their intersection in $\Q^3$ is a positive
integral unimodular lattice with these localizations, by the Chinese
remainder theorem after bounding denominators. It has an orthonormal
integral basis. Indeed in ranks three and two Minkowski's theorem
gives a nonzero vector of squared length below two, which splits off
a unit summand. In this basis the columns have entries in $\Z[1/N]$.
Clearing denominators and taking primitive representatives gives
the required frame, and a permutation puts $k=1$. Thus every imposed
equation is needed.
\end{proof}

\begin{corollary}\label{cor:families}
Either of the following conditions on the odd primes dividing $N$
suffices for a KS colouring.
\begin{enumerate}
\item All are $1$ or $3\bmod8$.
\item All other than $3$ are $1$ or $13\bmod24$.
\end{enumerate}
\end{corollary}
\begin{proof}
In the first case set $x_s=1$ when $s/2\equiv3\bmod8$.
The two bits are different exactly when $u\equiv3\bmod8$.
When $u\equiv1\bmod8$ both bits must vanish. Indeed the two even entries of the
odd-class vector have the same residue modulo four, since its
squared length is $1\bmod8$. Orthogonality then makes the $k$th
entry of each even-class vector divisible by four. Its squared
length is $2\bmod8$, so $s/2\equiv1\bmod4$ and likewise for $t/2$.

In the second case take $x_s=\boldsymbol1_{3\mid s}$. If exactly one
of $s,t$ contains $3$, then $u$ is $3$ or $7\bmod8$, hence $3$.
If neither does, $u$ is $1$ or $5\bmod8$. Both cannot contain $3$
since then $u\equiv1\bmod3$, which fails the test at $3$.
\end{proof}

\section{Which primes preserve the parity colouring?}
\begin{theorem}\label{thm:seven}
For every prime $p>3$ with $p\not\equiv5\bmod24$, $S_3(6p)$
admits a KS colouring.
\end{theorem}
In the notation of Corollary~\ref{cor:families} the rules cover $1,11,17,19$ and $1,13$ respectively.
For $7,23$ the behaviour of a single line matters. Even when several
frames have the same three norm classes, they may be unable to
share a line of a specified class.

\begin{lemma}\label{lem:unique}
Let $m=m(y)\ne1,3$. If no prime dividing $N$ splits in
$\Q(\sqrt{-m})$, at most one frame of $S_3(N)$ contains $y$.
\end{lemma}
\begin{proof}
Rescale $y$ to squared length $m$ over $R=\Z[1/N]$. The plane
$y^\perp$ has an operator $Jx=y\times x$ with $J^2=-mI$.
For two partners $x,z$ of $y$ write $z=a x+bJx$. The coefficients
are in $R$ by taking inner products, since the squared lengths of
$x,Jx$ are units there. The number $\alpha=a+b\sqrt{-m}$ has norm
a unit in $R$. At every prime above $N$ conjugation preserves
the valuation. Thus $\alpha/\bar\alpha$ is a global unit of the
imaginary quadratic field. Its only units are $\pm1$, so $x,z$
are parallel or perpendicular. Either possibility determines the
same frame.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:seven}]
It remains to handle $7,23$. Use the first congruence rule on all
lines whose classes omit $p$, including when the squared length
contains an even positive power of $p$. In a remaining frame the
unique class $h$ omitting $p$ is $1,2,3$ or $6$. The local condition
$(-h/p)=1$ excludes all four for $p\equiv23\bmod24$, and leaves
$3,6$ for $p\equiv7\bmod24$. In this last case precisely one of the
other two classes contains $3$, hence it equals $3p$ or $6p$.
The primes $3,p$ ramify in the corresponding imaginary quadratic
field, and so does $2$ since $3p\equiv5\bmod8$.
Lemma~\ref{lem:unique} applies. Give zero to the line of class
divisible by $p$ alone among $3,p$. Give the line of class divisible
by both the value needed to complete this frame. The uniqueness
lemma prevents any conflict. Unused lines can be assigned zero.
\end{proof}

\subsection*{Why the eighth class differs}
For the remaining primes a single congruence rule already fails
on the part of the system where squared lengths are squares.
This remains true however far out one has to go to meet the two
kinds of frame in the proof.

\begin{theorem}\label{prop:norm}
Let $p\equiv5\bmod24$ be prime. No colouring of $S_3(6p)$ can
agree on all class-one lines with the rule that selects a fixed
odd coordinate. In particular the congruence construction fails for every choice
of the bits.
\end{theorem}
\begin{proof}
We need an identity
\begin{equation}\label{eq:link}
 C^2+pD^2=2\cdot3^m,\qquad m\text{ positive and odd}.
\end{equation}
Here is a proof for every prime in the progression.
In $\Z[\sqrt{-p}]$, the full ring of integers, let $\mathfrak a$
be the prime over two and $\mathfrak b$ either prime over three.
The rational prime three splits since $p\equiv2\bmod3$.
The only nontrivial ideal class of order two is $[\mathfrak a]$.
Indeed any class fixed by conjugation has a conjugation-invariant
ideal representative. If $I=\alpha\bar I$ then $\alpha\bar\alpha=1$
and $\alpha=\gamma/\bar\gamma$ (take $\gamma=1+\alpha$ unless
$\alpha=-1$, then $\gamma=\sqrt{-p}$). Use $I/\gamma$.
In such an ideal only the ramified primes contribute to the class,
and the prime above $p$ is principal. The prime above two is
nonprincipal by its norm.

On odd-norm ideals the sign of the norm modulo four gives a class
character, since every element of odd norm has norm $1\bmod4$.
This also holds for a quotient of two odd-norm ideals which is
principal, by clearing odd denominators. Every class has such a
representative by removing the prime over two using $1+\sqrt{-p}$
of norm $1+p$ and valuation one at that prime. The sign is negative
on both $[\mathfrak b]$ and $[\mathfrak a]$, the latter represented
by $(1+\sqrt{-p})/\mathfrak a$ of norm $(1+p)/2\equiv3\bmod4$.
The finite class group thus has a cyclic Sylow two-subgroup of
order two. Indeed it has a unique involution and this involution
is not a square. Hence $[\mathfrak b]^m=[\mathfrak a]$ for some
odd $m$, so $\mathfrak a\mathfrak b^m$ is principal. This proves
\eqref{eq:link}. Both $C,D$ are odd.

Suppose the specified position is the first. Let $y$ have squared length $p$ and $x$ be a perpendicular unit
vector, both with odd denominators over $\Z[1/(6p)]$.
Write $z=y\times x$. Then $x,y,z$ have classes $1,p,p$.
The plane perpendicular to $y$ has the operator $Jv=y\times v$.
Multiplication by
\[
  \frac{(C+D J)^2}{2\cdot3^m}
   =\frac{C^2-pD^2}{2\cdot3^m}I+\frac{CD}{3^m}J
\]
is an isometry of this plane. Its first coefficient is even at two
and the second odd. When $x,y,z$ are integral at two with distinct
singleton odd supports, this operation interchanges the supports of
$x,z$. Both the old and new partners have primitive representatives
with allowed norms, since the coefficients have only powers of
three as denominators. If $y$ has odd support other than the first,
one of the two unit partners is selected, forcing $y$ to be zero.
If $y$ has odd support the first, apply this argument to $z$
using $x$ as its unit partner. Both $x,z$ have value zero and
$y$ is selected.

Take $x=e_2$ and $y=(a,0,b)$ where $p=a^2+b^2$, $a$ odd,
using the two-square theorem. We have just seen that $y$ must be
selected. The perpendicular vector $v=Cx+Dz$ has squared length
$2\cdot3^m$ and its unique even position is the first. Therefore
$v$ must be zero in the colouring. We now transfer this conclusion
to every signed permutation of $(2,1,1)$ with even position first.

Indeed when $9\mid v\cdot v$ and $v$ is primitive at three, all
three entries are nonzero modulo three. Write $v=t+3w$ for a sign
vector $t$. Then $t\cdot w\equiv1\bmod3$ and the isometry
$R_t=2tt^{\mathsf t}/3-I$ sends $v$ into $3\Z^3$. Divide by three
and repeat, also dividing out any common powers of three.
These operations preserve the odd positions. We reach squared
length six. Sign changes and permutations fixing position one
now give the asserted targets. Apply the entire isometry part of
each construction to $x,y,z$ as well. Their new coordinates have
odd denominators, the required squared lengths, and the same
pattern of singleton supports up to permutation fixing the first.
Thus the transformed $y$ is still forced to be selected, so each
target has value zero.

Both $(0,1,\pm1)$ have value zero by the first axis. Every sign
vector is perpendicular to one of these two rays, with a third
line of squared length six and even position first. Consequently
every sign vector must be selected. This forces both $(1,0,\pm1)$
to vanish, contradicting their frame with $e_2$.
\end{proof}

For $p=5,29,53$ the least odd exponents in \eqref{eq:link} are
$1,3,3$. For $p=101$ the identity $43^2+101\cdot5^2=2\cdot3^7$
illustrates why a fixed truncation may miss the interaction.

\begin{corollary}\label{cor:iff}
For a prime $p>3$ select a class-one line in $S_3(6p)$ precisely
when its primitive representative has odd first coordinate. This
assignment extends to a KS colouring of the entire system if and
only if $p\not\equiv5\bmod24$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:seven} preserves this rule in all seven positive
classes, while Theorem~\ref{prop:norm} forbids it in the eighth.
\end{proof}

\section{Two finite obstructions}\label{sec:cert}
Eriksson \cite[Theorem 1]{Eriksson} established both negative
cases below using $76$ and $86$ triples, respectively. His
Proposition 3 reports finite positive tests for $p=7,11,13,17,19,23$.
Theorem~\ref{thm:seven} proves colourability on the entire infinite
sets in each of these cases. We give an independent verification
of the two negative cases to make the role of \eqref{eq:link}
and the norm bounds transparent.

\begin{proposition}[Verification of two cases of Eriksson]\label{thm:bad}
Both $S_3(174)$ and $S_3(318)$ are KS uncolourable. In each case
$218$ complete frames suffice in the construction below.
\end{proposition}
Cortez, Morales and Reyes \cite[Table 1 and algorithm, step 1]{CMR}
report colourability in a bounded search for $6p$, $7\le p\le103$.
The distinction between a size bound and a divisibility bound
matters here. Our maximum squared length is $486p<(6p)^2$ for both
primes. Thus the colourable entry cannot hold under the literal
inequality in the table heading. The divisor enumeration in step 1,
applied with input $(6p)^2$, omits multiples of $27$ and is consistent
with our result.

\begin{proof}
Use $(p,a,b,c)=(29,5,2,5)$ or $(53,7,2,1)$. Then
$p=a^2+b^2$ and $c^2+p=54$. Start with the coordinate frame.
For every cyclic permutation $(n,r,s)$ of the three axes include
$(n,r+s,r-s)$. For signs $h,j$ independently in $\{\pm1\}$ put
\[
       g=r+hs,\quad y=ar+hbs,\quad z=-hbr+as .
\]
Include the frames
\[
 (n+jg,r-hs,2n-jg),\quad(n,y,z),\quad
 (u,cn+jv,jpn-cv)\quad ((u,v)=(y,z),(z,y)).
\]
The last frame has squared lengths $p,54,54p$. Keep all these
frames and also their images by each of the four maps
$2tt^{\mathsf t}-3I$ for $t=(1,\pm1,\pm1)$. Each map multiplies
squared lengths by nine. Reduce each vector to a primitive triple
with first nonzero entry positive. Sort each frame lexicographically
and discard repetitions.

The following exhaustive calculation has only $24$ terminal cases
for each prime. To specify it fully, at a branch choose the most
frequent unassigned ray in the original list of distinct frames,
breaking ties by lexicographically least triple.
\begin{quote}\small
Start with the empty assignment. Scan all frames repeatedly. Return
one conflict if a frame has two ones or three zeros. With one selected ray set
every unknown member to zero. With two zeros set the remaining member
to one. Once a pass makes no change, report success if every ray has
a value. Otherwise recurse with the chosen ray set to zero and then
to one. Add the two conflict counts and retain any success.
\end{quote}
\[
\begin{array}{rrrrrr}
\toprule
 p&\text{rays}&\text{frames}&\max\|v\|^2&\text{conflicts}&\text{successes}\\
\midrule
29&313&218&14094&24&0\\
53&349&218&25758&24&0\\
\bottomrule
\end{array}
\]
Each forced value is necessary and the two branches exhaust the
possibilities. This proves the proposition.
\end{proof}

\section{Prime divisors in dimensions seven to nine}\label{sec:seven}

We now let the squared length vary over a fixed prime support.

\begin{theorem}\label{thm:sevenhigh}
For $7\le d\le9$ and $N\ge1$, the following are equivalent.
\begin{enumerate}
\item $S_d(N)$ has a KS colouring.
\item $S_d(N)$ admits a proper $d$-colouring.
\item Every prime divisor of $N$ is $1\bmod4$.
\end{enumerate}
For a prime divisor $p\equiv3\bmod4$, representatives over
$\Z[1/p]$ of squared lengths $1$ and $p$ suffice for the obstruction.
\end{theorem}

In particular the primes $3\bmod4$ give an infinite divisibility
antichain in dimension seven as well. The support colouring in
Theorem~\ref{thm:nine} proves sufficiency.
For even $N$ use \cite[Theorem~5]{CMR}. Fix $p\equiv3\bmod4$,
put $R=\Z[1/p]$, and work in seven dimensions. A vector in $R^7$
of squared length $1$ or $p$ gives an allowed line by clearing
denominators. Conversely each line in $S_7(p)$ has such a
representative. In higher dimensions pad by axes, taking seven
positions containing the selected coordinate.

The difficulty in reducing Figure~\ref{fig:ring} to seven coordinates
is that two vectors of squared length $p$ could require different
integral changes of basis at two. We will arrange that every
comparison uses at least one vector of squared length one.
This also allows us to use just two ternary blocks.

\begin{lemma}\label{lem:sevenpair}
Let $x,y\in R^7$ have squared lengths $s\in\{1,p\}$ and $1$
respectively. If $x\cdot y$ is sufficiently small at infinity and
at two, the two rays cannot both be selected in a KS colouring of
$S_7(p)$.
\end{lemma}

\begin{proof}
We first give the changes needed in Lemma~\ref{lem:approx}.
For primitive pairs as above, equality of Gram matrices again
gives an isometry over $R$. At odd primes the residual nonsingular
part of the perpendicular space has rank at least three. Over
$\Q$ the perpendicular form has rank five, so the rational spin
correction still works. At two a unit vector has one or five odd
coordinates. Reflection in its difference from an axis at an even
coordinate is integral, since the squared length is twice a unit.
Take $y$ to the last axis in this way. Project $x$ perpendicular
to it and rescale to squared length $s$ by a unit near one, using
the same coefficients for both pairs.

In the remaining six positions a vector of squared length $1$ can
again be taken to an axis. For $s=p$ it has three odd coordinates,
by reduction modulo four. After permutation two such vectors
$u,v$ agree modulo two. Choose the sign so that
$s\pm u\cdot v\equiv2\bmod4$. Reflection in $(u\pm v)/2$ is
integral and matches the vectors up to sign. For the determinant
and spin corrections the complement has a basis of squared
lengths $s,s,s,1,1$. Indeed we can take as model the last axis
and the first column in a four-coordinate block of quaternion
multiplication of norm $s$. This complement represents $1,2,5$
and, for $s=p$, also $p$. For $s=1$ it represents $3$.
These give generators of the dyadic square classes, and a
reflection of norm one corrects determinant. Strong approximation
on the perpendicular spin group finishes the proof as in
Lemma~\ref{lem:approx}(2). The same argument takes a single
unit vector over $R$ to an axis.

We also use Lemma~\ref{lem:approx}(1) for a positive quaternary
form containing a hyperbolic plane at $p$. Here are the two
points in that extension. The spinor norm of the ternary stabilizer
at a finite place is onto. Its even Clifford algebra is quaternionic,
and on the projective multiplicative group the spinor norm is
reduced norm modulo squares. Use surjectivity of local quaternion
norms \cite[Ch.~13]{Voight}. For strong approximation, the spin
group of a quaternary form is the norm-one group of the quaternion
algebra over its quadratic discriminant algebra, viewed by
restriction of scalars. This is the even Clifford algebra description
of $\operatorname{Spin}_4$. Over a split centre take the two factors.
At $p$ isotropy makes the quaternion algebra split at every factor
above $p$. Indeed the isotropic plane gives a nontrivial idempotent
$uv$ with $u^2=v^2=0$ and $uv+vu=1$. Its complement $vu$ is
conjugate to it by the even product of $u+v$ and a nonisotropic
vector perpendicular to both. Hence
\cite[Theorem~2.3]{Strong} applies over the centre, factor by
factor. The rational point and local lifting argument in
Lemma~\ref{lem:approx}(1) now applies in rank four.

\smallskip\noindent\emph{The model pair.}
Suppose first the pair is primitive. Use the following orthogonal
coordinates over $R$, taking the first four columns from
quaternion multiplication of norm $s$.
\[
\begin{array}{c|ccc}
 &1&3&3\\ \hline
 \text{Squared lengths}&s&s,s,s&1,1,1\\
 z&1&0&0\\
 x&a&X&0\\
 y&b&0&Y\\
 w&0&U&V
\end{array}
\]
Write $x\cdot y=sab$, taking $a=2^k/p^m$ fixed and small at
both places and then $b\in R$ small at both places.
Choose primitive ternary blocks with
\[
                   |X|^2=1-a^2,\qquad |Y|^2=1-sb^2 .
\]
Indeed these are positive and congruent to $1\bmod8$ at two.
After clearing a squared power of $p$ apply the three-square
theorem. To see that the representations can be primitive, at
any odd prime dividing all entries the standard ternary lattice
represents the same number primitively, by a hyperbolic plane
modulo the prime and smooth lifting. By local Witt extension
replace the lattice there by an isometric one containing the
given vector primitively. Keep it elsewhere. Intersecting gives
a positive integral unimodular ternary lattice, which has an
orthonormal basis by Minkowski's theorem as in
Lemma~\ref{lem:primitive}. Thus we can take both blocks primitive
away from $2,p$. This model has the specified Gram matrix and
is primitive, so the isometry assertion above applies.

If $x,y$ are selected they exclude every basis position except
$z$. To force a second selection perpendicular to $z$ we seek
$w$ of squared length $s$ with
\[
        X\cdot U=a,\qquad Y\cdot V=sb,\qquad
                       s|U|^2+|V|^2=s.
\]
After centring, the form on $X^\perp\oplus Y^\perp$ has rank four,
with positive right hand side
\[
                   s-\frac{sa^2}{1-a^2}-\frac{s^2b^2}{1-sb^2}.
\]
The first binary summand has determinant $1-a^2$ modulo squares.
Since $v_p(a)<0$, its negative is a square in $\Q_p$, giving the
required hyperbolic plane. At two the minimum-norm particular
solutions are small. In its ternary block $X$ can be taken to
a multiple of an axis by an integral isometry, since its norm is
a square near one and the normalized vector has just one odd
coordinate. Use a perpendicular axis in that block to realize
the remaining norm by taking a square root near one.

At odd primes outside $p$ both linear conditions remain independent.
If the restriction to their common kernel is nonsingular on
reduction, use a hyperbolic plane to find a smooth solution.
Otherwise, for example if $X$ is isotropic, vary $U$ by a multiple
of $X$. The linear coefficient in the norm equation is $2sa$,
nonzero since $a^2=1$ on reduction. For an isotropic $Y$ the
coefficient is $2sb$ with $sb^2=1$. This gives a smooth solution
in every case. Lift and use the quaternary approximation just
proved. Reflection in $z-w$ is integral over $R$, since its squared length
is $2s$ and $s$ is invertible. It fixes $x,y$ and forces $w$,
contradicting $w\perp z$.

\smallskip\noindent\emph{Removing primitivity.}
Take the unit member to $e_1$ and write $t$ for the first coordinate
of the other member $x$. Repeat Lemma~\ref{lem:reflect} with
six free entries of $v$ and choose $c\equiv1$ at the odd primes
outside $p$ dividing $s-t^2$. Avoid $A=0$ and $sA^2=t^2$ over
$\Q$, where $A=1-2c^2$. Dependence of $h_1$ and $x$ modulo an
odd prime forces $sA^2=t^2$ there and forbids at most two vectors
$v$, since the proportionality constant squares to $s$ or $1/s$.
At such a prime $c$ cannot vanish by the imposed congruence.
A dependence of $e_1,h_i$, $i>1$, forces $A=0$ and excludes at
most twelve further vectors in all. A hyperbolic plane gives at
least $\ell^4$ smooth choices in six variables, and four squares
again handle two. Thus Lemma~\ref{lem:approx}(1) gives the required
reflection. The primitive case for two unit vectors forces $h_1$
from $e_1$, and its application to $h_1,x$ excludes $x$.
\end{proof}

\subsection*{The finite tests}
Choose coordinate zero in a seven-dimensional coordinate frame,
and let $q=3$ or $7$ according to $p\bmod8$. Take the rows of
\[
     B(a,b,c,d)=\begin{pmatrix}
       a&b&c&d\\-b&a&-d&c\\-c&d&a&-b\\-d&-c&b&a
     \end{pmatrix}
\]
for every signed permutation of $(0,1,1,1)$ if $q=3$, and of
$(2,1,1,1)$ if $q=7$. Also use the rows of
\[
                  (6/n)J_n-3I_n,\qquad n=3,6,
\]
where $J_n$ has all entries one. The rows within each matrix
are orthogonal. Their squared lengths are $q$ in the first
family and $9$ in the second. Place every matrix on every subset
of the right size containing zero, in increasing order, and allow
arbitrary column signs.

Retain only rows meeting coordinate zero. Each resulting set must
contain a selection. Forbid perpendicular pairs only if at least
one row has squared length $9$. The following recursion verifies
inconsistency.
\[
\begin{array}{c|rrrrr}
\toprule
 q&\text{Rows}&\text{Sets}&\text{Mixed pairs}&
 \text{Pairs of norm }9&\text{Conflict leaves}\\
\midrule
3&1392&412&14400&76500&6\\
7&1972&572&103680&76500&16\\
\bottomrule
\end{array}
\]
Make coordinate zero positive, discard duplicates and number
the rows lexicographically starting at $0$. Delete duplicate sets.
At each step remove excluded rows and choose a shortest remaining
set $T$, breaking ties by the least $\sum_{i\in T}2^i$. An empty set
gives a conflict. Branch over the possible selections in $T$.
For each choice discard all sets containing it and exclude its
forbidden partners. No branch discards every set. If occurrences
of a row can be chosen separately, take the union of all choices.
The same contradiction applies provided the indicated conflicts
hold between all occurrences.

\subsection*{Approximating the tests}
\begin{proof}[Proof of Theorem~\ref{thm:sevenhigh}]
At infinity and at two scale the first family by a square root
of $p/q$ and the second by $1/3$. The ratio is positive and $p/q\equiv1\bmod8$. We need a common change of coordinates
that leaves the chosen axis fixed. Its purpose is to put all the
unit bases in the spin group image at once.

Let $g$ be the product of reflections with normals $e_1$ and
$e_1+e_2+e_3$, indexed away from zero. It fixes $e_0$, has spinor
norm $3$ modulo squares and is integral at two.
Apply $g$ to every target. Before applying $g$, complete a unit
basis by the unused axes. Up to signs on the used block the
matrix is reflection in its all-ones vector. A sign change makes
the determinant positive without changing the spinor norm $n$.
For $n=6$ interchange two basis vectors and change one sign,
multiplying the spinor norm by two. Thus both sizes give class
$3$. After applying $g$ all these bases lift to the spin group.
All used subsets are taken in their indicated coordinate positions.
The coordinate sign changes in the construction also lift after
a determinant correction by one column sign, since axis reflections
have spinor norm one.

For the first family start from a fixed $R$-basis of squared
lengths $p,p,p,p,1,1,1$ given by quaternion multiplication and
three axes. At the two places take it to the four scaled target
vectors after $g$, completed by any orthonormal basis of their
complement. At two we start with the three unused axes after $g$,
so the map and its inverse are integral. Adjust determinant and
spinor norm on that complement. In the standard ternary lattice,
reflections of norms $1,2,3,5$ are integral and give all required
corrections since $2,3,5$ generate the dyadic square classes.
The complement stays perpendicular to $e_0$.

Strong approximation on the seven-dimensional spin group now
gives bases over $R$ as close as desired to all targets at both
places, independently for each occurrence. At every other prime
outside $p$ impose integrality. All positions outside the retained
rows have small inner product with $e_0$ and are excluded by
Lemma~\ref{lem:sevenpair}. Every forbidden pair in the finite
test has small inner product and one member of squared length
one, so the lemma applies again. Finiteness allows all the
approximations to meet these requirements simultaneously.
The finite contradiction proves the theorem.
\end{proof}

\section{Two nonsquare norms in dimension eight}\label{sec:eight}

The seven-dimensional proof uses no conflict between two rows
of squared length $p$. In eight dimensions we can enforce these
conflicts too. This gives a different finite test in which all
moving rows have the same squared length. The additional basis
for $p\equiv7\bmod8$ comes from the octonions.

\begin{theorem}\label{thm:eight}
For each prime $p\equiv3\bmod4$ there is an obstruction in
$S_8(p)$ using the coordinate basis, bases obtained by quaternion
multiplication on four positions with signed coordinates and axis
padding, and, for $p\equiv7\bmod8$, bases obtained by octonion
multiplication. For the auxiliary exclusions we also use the
reflections and mixed bases of Lemma~\ref{lem:eightpair}.
\end{theorem}

Keep $R=\Z[1/p]$.
\subsection*{An exclusion in eight dimensions}
We first adapt Figure~\ref{fig:ring}. Two changes save two
coordinates. The pair condition permits a basis of mixed squared
lengths, and we can take the last entry of the reflected vector
inside one of the two blocks.

\begin{lemma}\label{lem:eightpair}
Two vectors of squared length $p$ over $R$ in eight dimensions
cannot both be selected if their inner product is sufficiently
small at infinity and at two.
\end{lemma}
\begin{proof}
We record the local details of the reduction to a model pair.
Lemma~\ref{lem:approx}(1) also holds in rank five. The stabilizer
then uses a perpendicular form of rank four, which represents
every nonzero local scalar at finite places. Indeed if anisotropic,
adjoin the negative of the desired scalar and use isotropy in rank
five. This is enough to correct the spinor norm. Strong approximation
is still applied to the spin group of the original form of rank five.

Lemma~\ref{lem:approx}(2) works in eight coordinates for primitive
pairs of squared length $p$ with sufficiently small dyadic inner
product. Use as coordinates a basis of squared length $p$ obtained
from two copies of quaternion multiplication by a vector of norm
$p$. Lagrange gives such a vector and the change of coordinates
is invertible over $R$. The form becomes $pI_8$, so divide by $p$
and use unit vectors. At two a vector of norm one has one or five
odd coordinates. For an even coordinate $j$, reflection in
$x-e_j$ is integral since its squared length is twice a unit.
It takes $x$ to $e_j$. Project the second vector perpendicular
to the first and normalize using a square root near one. The
same argument works in the remaining seven positions. Thus the
two lists can be placed near the same two axes. In the proof of
Lemma~\ref{lem:approx}(2) the dyadic complement now has rank six,
which suffices for the eight norm classes there by four squares.
At odd primes the residual nonsingular part has rank at least
four. All spin corrections in that proof therefore apply.

Suppose first that the pair is primitive. Use an orthogonal basis of
squared lengths
\[
              \underbrace{1}_{z}\ ,\quad
              \underbrace{1,1,1,p}_{X}\ ,\quad
              \underbrace{p,p,p}_{Y}
\]
from one four-dimensional quaternion multiplication. Denote the
two block forms by $Q_X,Q_Y$ and their inner products by the same
subscripts. As in Lemma~\ref{lem:primitive} write the given inner
product as $ab$ with $a=2^k/p^m$ small at both places and $b\in R$
also small at both places. We seek
\[
 x=(a,X,0),\qquad y=(b,0,Y),\qquad
 Q_X(X)=p-a^2,\qquad Q_Y(Y)=p-b^2
\]
with both blocks primitive at every odd prime other than $p$.

As in Lemma~\ref{lem:sevenpair}, every positive element of $R$
congruent to $1\bmod8$ is a sum of three squares with the entries
primitive away from $2,p$.

For $Y$ use $1-b^2/p\equiv1\bmod8$. For $X$ take a last entry
$c\in R$ such that $L=p-a^2-pc^2$ is positive and $L/4^j$ is a
dyadic unit congruent to one modulo eight, for a fixed large $j$.
Indeed take $c$ near zero at infinity and near the square root
of $1-(a^2+4^j)/p$ at two. Apply the ternary assertion to $L/4^j$
and multiply by $2^j$ for the first three entries of $X$. These
choices give the required primitivity. At two $X$ is close to
a signed last axis. An integral change within $Y$ places it near
a coordinate axis by the reflection argument above.

It now suffices to exclude this model pair. Both selections force
$z$, since every other basis vector is perpendicular to at least
one selection. Seek a unit vector $w=(0,U,V)$ satisfying
\[
          \langle X,U\rangle_X=a,\qquad
          \langle Y,V\rangle_Y=b,\qquad Q_X(U)+Q_Y(V)=1.
\]
After centring, the rank is five and the right hand side is
$1-a^2/(p-a^2)-b^2/(p-b^2)>0$. At two use the minimum-norm
particular solutions $aX/(p-a^2)$ and $bY/(p-b^2)$. In the first
block the projection of a unit coordinate axis onto
$X^\perp$ has squared length close to one. A dyadic multiple gives the
remaining norm. At odd primes outside $p$ the linear constraints
are independent on reduction and the form on their common kernel
has nonsingular rank at least three. Use a hyperbolic plane and
smooth lifting as in Lemma~\ref{lem:primitive}. The rank-five
approximation just proved gives the required $w$ over $R$.
Reflection in $z-w$ fixes $x,y$, preserves the lattice and forces
$w$. This contradicts $w\perp z$.

Finally remove primitivity. Any vector of squared length $p$ is
the first column of a basis of that squared length over $R$,
by left multiplication in the octonions. In these coordinates
divide the form by $p$. Apply the reflection construction of
Lemma~\ref{lem:reflect} with eight columns, taking $t=y_1$.
That construction needs only the smallness of $t$ at both places
here. The seven variables in $v$ suffice for the local
four-square representation at two and for strong approximation.
At an odd prime there are at most $2+14$ forbidden vectors and
at least $\ell^5$ smooth solutions from a hyperbolic plane.
Thus the eight primitive pairs $(h_1,y)$ and $(e_1,h_i)$ for
$i>1$ have small inner products at both places. Returning to the
original form multiplies these products by the fixed number $p$.
The primitive assertion first forces $h_1$ and then excludes $y$.
\end{proof}

\subsection*{Two finite tests}
Suppose axis zero is selected. On six coordinates $0,\ldots,5$ put
\[
 B(a,b,c,d)=
 \begin{pmatrix}
 a&b&c&d\\-b&a&-d&c\\-c&d&a&-b\\-d&-c&b&a
 \end{pmatrix}.
\]
For $q=3$ use all signed permutations of $(0,1,1,1)$ and for $q=7$
use those of $(2,1,1,1)$. Embed the rows on zero and any three
other coordinates, in increasing order, and allow independent
column signs. In each such basis require a selection among the
rows meeting coordinate zero. Require that selected rows never
be orthogonal, including rows from different bases. For $q=7$
also exclude any row perpendicular to
\begin{equation}\label{eq:extra}
                        (1,1,1,1,1,0).
\end{equation}
These conditions are inconsistent in both tests. Here is a
reproducible enumeration. Identify signs by making coordinate
zero positive. Sort the live rows and the sets of live rows
lexicographically, deleting duplicates. Initially exclude the
rows specified by \eqref{eq:extra} in the second test only.
\[
\begin{array}{c|rrrrr}
\toprule
q&\text{Rows}&\text{Sets}&\text{Orthogonal pairs}&
   \text{Initial exclusions}&\text{Conflict leaves}\\
\midrule
3&40&80&240&0&6\\
7&320&160&6720&36&7\\
\bottomrule
\end{array}
\]
At each node remove excluded rows from the remaining sets and
choose the shortest set, breaking ties lexicographically. An
empty set is a conflict. Branch over its possible selections,
deleting all sets hit by the chosen row and excluding that row
and all its perpendiculars. No branch deletes every set. This
also applies when different occurrences of a row are allowed
separate decisions, provided every perpendicular pair remains
forbidden. Indeed take the union of the selections.

\subsection*{Realizing the two tests}
\begin{proof}[Proof of Theorem~\ref{thm:eight}]
Put $q=3$ or $7$ according to $p\bmod8$. At infinity and at two
choose square roots of $p/q$. We approximate the test rows scaled
by these roots. Every nonzero coefficient and every specified
zero in position zero of a row must be respected. Approximation
alone will handle the remaining orthogonalities by
Lemma~\ref{lem:eightpair}.

For $q=7$ approximate each scaled quadruple by a quaternion of norm
$p$ over $R$. Indeed fix one integral quaternion of norm $p$,
divide the local targets by it and use strong approximation on
the norm-one quaternion group, split at $p$. At all other odd
primes impose integrality. Use the same matrix $B$ on the resulting
quadruple, with the prescribed column signs.

For $q=3$ the zero of each quadruple must remain zero. Take an
integral vector of squared length $p$ in three variables by the
three-square theorem. Rotate it to approximate the scaled triple
at the two places up to a common sign at each place. To justify
the spin condition at two, take a proper isometry carrying the
vector to the target. The perpendicular plane of the target has
form $2(u^2+uv+v^2)$ after sign changes. This represents twice
every unit, since $u^2+u+1$ represents every odd dyadic unit by
Hensel lifting. Products of two perpendicular-plane reflections
therefore correct every unit spinor class. One reflection in the
target and one in this plane change the target sign and the parity
of the spinor valuation. Thus the desired local map lifts to
$\operatorname{Spin}_3$. At infinity every rotation lifts.
Apply strong approximation as above and insert the zero again.
The resulting rows in both cases form orthogonal bases of their
four positions, which we pad by coordinate axes.

For $q=7$ we must also produce the extra exclusion. Approximate
the scaled vector $(1,\ldots,1)$ in seven positions by a vector
of squared length $p$ over $R$ using Lemma~\ref{lem:approx}(1).
At odd primes away from $p$ use a hyperbolic plane as before.
Give it zero scalar coordinate in the octonion algebra. Multiplication
by this purely imaginary octonion gives an orthogonal basis of
squared length $p$. In the usual signed multiplication table each
column has one zero, in its diagonal position. The other entries
are the seven coefficients up to signs and permutation. This
follows also by writing the octonions as quaternion pairs, with
\[
 (a,b)(c,d)=(ac-\bar d b,\,da+b\bar c),\qquad
 N(a,b)=N(a)+N(b).
\]
The norm is multiplicative by expansion.

The chosen column meets coordinate zero, so its missing position
is different from zero. Take six coordinates including zero and
the missing position, labelling the latter $5$. Independent row
signs on the six coordinates put the limiting pattern of this
column in the form \eqref{eq:extra} at both places, up to the
respective scalar. Apply the same signs to the test vectors when
placing them in the original coordinates. Their remaining two
entries vanish. Perpendicularity to \eqref{eq:extra} in the test
now means that the inner product with the chosen column is small
at both places. All possible choices of the column can be included
before any selection.

In every padded basis the chosen axis rules out all positions
missing coordinate zero. All pairs required perpendicular in the
test have arbitrarily small inner product simultaneously at the
two places, since there are only finitely many. Lemma~\ref{lem:eightpair}
forbids their joint selection. This contradicts the corresponding
finite test.
\end{proof}

\section{Two forced choices in six dimensions}\label{sec:six}
Fix an odd prime $p$, put $R=\Z[1/p]$, and write $Q(x)=x\cdot x$.
In this section we use only unit vectors over $R$. We will prove
that all their KS colourings are determined modulo four. First we
have to show that a finite list of congruences suffices. The list
will involve some auxiliary primes, which we remove in the next
section.

\newpage \begin{lemma}\label{lem:sixnear}
There is a finite set $S$ of primes, containing $2$ and omitting
$p$, with the following property. If the inner product of two unit
vectors over $R$ is sufficiently small at infinity and at every
prime in $S$, no KS colouring selects both.
\end{lemma}

The two ternary blocks of Lemma~\ref{lem:sevenpair} no longer
fit beside a common axis. With a binary block, a prescribed norm
need not be representable. We choose the binary block just once.
A second application of the same construction moves the last
orthogonality condition to a ternary quadratic equation. We give
the details of its integral solution because a local solution
of a ternary equation can have a spinor obstruction.

\begin{lemma}\label{lem:ternary}
Let $H$ be a positive definite rational ternary form isotropic
at $p$, and let $m>0$ be rational. Suppose
$D=-m\det H$ is in the square class of $-1$ at two. Suppose
$H(u)=m$ has local points everywhere. At odd primes different
from $p$ impose any nonempty open local conditions on the
quadric, equal to integrality in fixed coordinates at almost
all primes. There is a rational point satisfying them all.
\end{lemma}
\begin{proof}
Take a rational point $u_0$ by Hasse--Minkowski. At each of a
finite set of odd primes $\ell\ne p$ take a proper isometry
carrying it to an allowed point. Include all primes of bad
reduction of the form, the point and its perpendicular lattice,
and all primes with additional conditions. Write $c_\ell$ for
the spinor square classes of these isometries.

We can find a positive rational $c$ of the required classes there,
having valuation zero at all other odd primes except possibly
one prime split in $\Q(\sqrt D)$. Indeed start with the product
of the prescribed primes of odd valuation. Multiply by a prime
in a progression giving the desired unit classes. The squarefree
representative of $D$ is odd and congruent to $3\bmod4$.
Consequently, after fixing the odd residue conditions, either
choice of quadratic character is available by varying the
progression modulo four, by quadratic reciprocity. Use Dirichlet's
theorem to take a new split prime.

There is a rational proper isometry $g$ of spinor norm $c$.
The even Clifford algebra is a definite quaternion algebra,
with reduced norm representing every positive rational by local
surjectivity and Hasse--Minkowski. Its conjugation action gives
the assertion. At the remaining good odd primes the stabilizer
of $u_0$ contains a rotation of spinor norm $c$ locally. Indeed
the binary perpendicular form has discriminant $D$ up to squares
with the sign convention $-\det$. Products of two reflections
give the norm group of the quadratic algebra. At an unramified
prime it contains all units, and at the new split prime all
classes. Thus the local moves taking $u_0$ to allowed points
can all be chosen of the same spinor class as $g$.
Their quotients on the right by $g$ lift to the spin group.
Use strong approximation away from $p$ on this group, which is
split at $p$, acting on $gu_0$. Impose the open conditions at
the finitely many required primes and an integral subgroup at
the other good primes. There is no condition at two or infinity.
\end{proof}

\subsection*{Three integral changes of basis}
We specify the uses of Lemma~\ref{lem:approx}(2) in dimension six.
The same proof works when the rational perpendicular form has
rank at least three and contains a hyperbolic plane at $p$, and
the local lists admit integral matching with both determinant
and spinor corrections. In rank four use the two-factor argument
of Lemma~\ref{lem:sevenpair}. In rank three use the quaternion
norm argument of Lemma~\ref{lem:ternary} to correct the rational
spinor class. At odd primes outside $p$, independence on reduction
suffices for integral matching by the skew correction in
Lemma~\ref{lem:approx}(2). For the two corrections it suffices
that the residual perpendicular space have nonsingular rank at
least two, since a nonsingular binary form represents every
nonzero element of a finite field of odd order.

At two a unit vector has one or five odd coordinates. A reflection
in its difference from an axis at an even coordinate takes it to
that axis integrally. A unit vector on the remaining five
coordinates has only one odd coordinate, since five odd squares
sum to $5\bmod8$. The same argument works for a pair of unit
vectors whose inner product lies in $4\Z_2$, by projecting the
second perpendicular to the first and dividing by a square root
of its new squared length. In a standard complementary lattice
of rank at least three, reflections of squared lengths $1,2,3,5$
are integral and allow both corrections.

It follows that any unit vector over $R$ extends to an orthonormal
basis. Two primitive pairs of unit vectors with the same inner
product $t\in4\Z_2$ and $0<|t|<1$ are integrally isometric over $R$.
Indeed $v_p(t)<0$, so the plane they span is hyperbolic at $p$,
since $t^2-1$ is a square there. The ambient six-space has Witt
index at least two at $p$, by isotropy in rank five and the two
hyperbolic planes in the standard four-space at an odd prime.
Thus the remaining four-space is isotropic. The third use, on a
triple, will require an additional primitivity condition.

\subsection*{A fixed binary block}
Choose once and for all
\[
                   a^2+Q(X)=1,\qquad X\in R^2,\quad
                   0<|a|<1,\quad a\in4\Z_2 .
\]
Here $a\in R$. To make this choice, rotate a coordinate axis in
three-space by an element of the spin group. At infinity prescribe a
first coordinate strictly between zero and one, at two stay near the
identity starting with the second axis, and impose integrality at
the other primes outside $p$. The standard ternary form is
isotropic at $p$. Write $X=gP$ with $g$ a positive integer prime
to $2p$ and $P$ primitive over $R$, and set
$A=Q(P)=(1-a^2)/g^2$. Include in $S$ the prime two and all
primes other than $p$ dividing $agA$ in $R$.

Let the inner product of a primitive pair be $t=a^2 d$, and set
$b=ad$. We may take $t\ne0$. Its smallness makes $d\in R$,
with $d$ and $d/g^2$ as small as necessary at $S$ and at infinity.
In particular $0<|b|,|d|<1$. Choose primitive $Y,Y'\in R^3$ with
\[
              B=Q(Y)=1-b^2,\qquad B'=Q(Y')=1-d^2.
\]
These exist by the primitive three-square argument in
Lemma~\ref{lem:sevenpair}. Using blocks of sizes $1,2,3$, take
\[
             x=(a,X,0),\quad y=(b,0,Y),\quad z=(1,0,0).
\]
The pair is primitive because $Y$ is primitive and $x$ has squared
length one. It therefore models the given pair by the integral
isometry just proved. If $x,y$ are selected then $z$ is forced,
since every other axis is perpendicular to one of them.

We seek a vector $w$ perpendicular to $x$ such that the triple
$(w,y,z)$ is integrally isometric to
\begin{equation}\label{eq:secondmodel}
                  (e_1,\ (a,X,0),\ (d,0,Y')) .
\end{equation}
In this model selecting the last two forces the first. The same
would then hold for $y,z$, giving a contradiction.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \h/\LL/\RR/\piv/\aaX/\bbX in {0/x/y/z/a/b,7.12/y/z/w/a/d}{
 \begin{scope}[xshift=\h cm]
 \fill[PaleOchre,rounded corners=2pt] (.36,.18) rectangle (1.15,2.76);
 \fill[PaleBlue,rounded corners=2pt] (1.26,.18) rectangle (3.04,2.76);
 \fill[PaleTeal,rounded corners=2pt] (3.15,.18) rectangle (5.6,2.76);
 \node at (.75,3.03) {$1$};
 \node at (2.15,3.03) {$2$};
 \node at (4.37,3.03) {$3$};
 \node at (0,2.29) {$\LL$};\node at (0,1.52) {$\RR$};
 \node[text=Rust] at (0,.63) {$\piv$};
 \node at (.75,2.29) {$\aaX$};\node at (.75,1.52) {$\bbX$};
 \node[text=Rust] at (.75,.63) {$1$};
 \node[text=Blue] at (2.15,2.29) {$X$};
 \ifdim\h pt=0pt\node[text=Teal] at (4.37,1.52) {$Y$};
 \else\node[text=Teal] at (4.37,1.52) {$Y'$};\fi
 \draw[Ink!40] (-.18,1.11)--(5.6,1.11);
 \foreach \a/\b in {2.15/1.52,2.15/.63,4.37/2.29,4.37/.63}{\node[Ink!65] at (\a,\b) {$0$};}
 \end{scope}}

\node[text=Ink,font=\footnotesize] at (6.2,1.88) {$b=ad$};
\node at (2.7,-.23) {$x\cdot y=ab$};
\node at (9.8,-.23) {$y\cdot z=ad$};
\draw[->,thick,Rust] (-.17,.61) -- (-.40,.61)--(-.40,-.78)--(6.5,-.78)--(6.5,1.43)--(6.79,1.43);
\node[fill=white,text=Rust] at (3.0,-.78) {$z$ enters the second pair};
\node[font=\small\bfseries,text=Rust] at (9.8,-.78) {$w\perp x$};
\end{tikzpicture}
\caption{Two different orthogonal coordinate systems. The first
choice of $z$ leaves the inner product $b$ with $y$. Since $b=ad$,
the same binary block $X$ can be used again. The second coordinate
system must place its first axis perpendicular to the original $x$.}
\label{fig:twice}
\end{figure}

\subsection*{Solving for the second axis}
Write $w=(d,U,V)$. We need
\begin{equation}\label{eq:ternary}
      X\cdot U=-ad,\quad Y\cdot V=a(1-d^2),\qquad
      Q(U)+Q(V)=1-d^2 .
\end{equation}
Subtracting the minimum-norm particular solutions gives the ternary
form $H$ on $X^\perp\oplus Y^\perp$ and the right hand side
\[
 m=1-d^2-\frac{a^2d^2}{1-a^2}-\frac{a^2(1-d^2)^2}{B}.
\]
This is positive for small $d$. Since $v_p(b)<0$, the binary
plane $Y^\perp$ is hyperbolic at $p$, by the square class of
$-B$. At two the form is integrally equivalent to three squares
and $m\equiv1\bmod8$. Indeed the first summand has unit generator
of squared length $1-a^2$, a square, and $Y$ can be put along
an axis by an integral ternary rotation up to sign. Every local
solution is integral at two, since a primitive sum of three
squares cannot vanish modulo four. The translations used in
centring are integral there. In particular Lemma~\ref{lem:ternary}
has its required discriminant class.

At every odd $\ell\ne p$ require that
\begin{equation}\label{eq:triple}
                 w,\qquad (y-aw)/g,\qquad z-dw
\end{equation}
be integral and independent on reduction. We give the local
solutions explicitly. If $\ell\mid a$, then $g,A$ are units.
Modulo $\ell$ take $U$ to be a quarter turn of $X$ and $V=0$.
This is a smooth solution of \eqref{eq:ternary}, and the three
reductions in \eqref{eq:triple} are independent.

Otherwise write $(y-aw)/g=(0,L,M)$. The equivalent equations are
\[
       P\cdot L=t/g^2,\qquad Y\cdot M=gA,\qquad
                          Q(L)+Q(M)=A.
\]
It suffices to make $L$ nonzero on reduction. For $A$ a unit
choose $L$ outside the line of $P$ subject to the first equation.
If $B$ is a unit, the remaining binary plane $Y^\perp$ represents
every residue, so the other equations can be solved. If $B$ vanishes
on reduction, $gA$ is a unit since $d$ is small at the primes of
$gA$. Vary $M$ by a multiple of $Y$ to solve the last equation.
These solutions are smooth by the choice of $L$.

When $A$ vanishes on reduction, $P$ is nonzero isotropic in the
binary block, so $-1$ is a square in the residue field. Now $B$
reduces to one and $t/g^2$ to zero. Take $L=P$ and a nonzero
isotropic $M$ in the split plane $Y^\perp$. This solution is
smooth as $M$ is independent of $Y$. Hensel lifting gives all the
required open conditions. At almost all primes these conditions
are just integrality because the Gram determinant in
\eqref{eq:triple} is $AB'$. Apply Lemma~\ref{lem:ternary}.

\subsection*{Matching the two coordinate systems}
The triple \eqref{eq:triple} has diagonal Gram matrix
$\diag(1,A,B')$, as does the corresponding scaled triple of
\eqref{eq:secondmodel}. The latter is primitive by construction.
At odd primes outside $p$, $A,B'$ never vanish together on
reduction. Thus the residual perpendicular space has nonsingular
rank at least two. At two, $z$ is an axis and the projection of
$y$ into its complement is a unit multiple of an axis after
integral rotation in the last three coordinates. Projecting $w$
off these two leaves a vector of squared length congruent to one
modulo eight in four standard coordinates. It can likewise be
matched to a multiple of an axis. The model triple has the same
property, or one can orthogonalize it in the order $z,y,w$ using
the same Gram matrix. The complementary lattices at two are
standard ternary lattices. Finally the rational perpendicular
space in the model contains $(Y')^\perp$, hyperbolic at $p$ since
$v_p(d)<0$. The integral matching argument above now gives the
required isometry, and Figure~\ref{fig:twice} excludes the pair.

\begin{proof}[Completion of the proof of Lemma~\ref{lem:sixnear}]
To remove primitivity, take one vector to the first axis. Follow
Lemma~\ref{lem:reflect} in six dimensions. Take $c$ sufficiently
close to one and $v$ close to zero at every place of $S$ as well
as at infinity. At odd places of $S$ the five-square form contains
a hyperbolic plane, so it represents $1-c^2$ with small entries.
There is no bad equality at those places since $A_0=1-2c^2$ is
a unit and the original inner product is small there. At any
other odd prime outside $p$ needing attention there are at most
twelve forbidden vectors and at least $\ell^3$ smooth choices.
Use the rank-five case of Lemma~\ref{lem:approx}(1) explained
in Lemma~\ref{lem:eightpair}. The resulting reflection gives
six primitive comparisons small at all the stipulated places
and the same contradiction as in Lemma~\ref{lem:reflect}.
\end{proof}

\section{All unit colourings in dimension six}\label{sec:unitcount}

\begin{theorem}\label{thm:unitcount}
Let $R_0$ be any subring of the rationals properly containing
$\Z$ with $1/2\notin R_0$. Reduction modulo four determines every
KS colouring on the unit sphere in $R_0^6$. There are
\[
              36^2=1296\quad\text{KS colourings},\qquad
              (76\cdot6!)^2=2994278400
                      \quad\text{labelled proper six-colourings}.
\]
Every KS colouring occurs as a colour class. The same description
and counts hold over $\Z_2$.
\end{theorem}

\subsection*{Removing the auxiliary primes}
First take $R=\Z[1/p]$ as in \S\ref{sec:six}. The unit sphere
over $R$ is dense in the product of the real unit sphere and
the integral unit spheres over $\Z_\ell$, $\ell\in S$. Indeed at
each place take a rotation carrying the first axis to the given
vector and correct its spinor norm on the complement. For integral
targets the rotation need only have integral first column.
Use strong approximation for the spin group in six variables
and impose integrality at all other primes outside $p$.
The same argument gives simultaneous approximation of every
tuple of orthogonal unit pairs. At a finite place the rational
complementary form of rank four represents every nonzero scalar,
as in Lemma~\ref{lem:eightpair}.

Two global vectors sufficiently close throughout this product
have equal values in every KS colouring. Complete one to a basis
over $R$. All its entries are bounded at the specified places,
so each of its other members has sufficiently small inner product
with the second vector for Lemma~\ref{lem:sixnear}. Thus selection
of either vector implies selection of the other. The colouring
extends uniquely to a locally constant function of the tuple,
which still satisfies the pair condition. Connectedness removes
the real variable.

For each finite factor use the frames obtained from the axes by
integral rotations of square spinor norm. Any tuple of such frames
has sum one by strong approximation, and each frame can be
permuted independently by an even permutation. Every integral unit
vector occurs, by the integral corrections on its complement.
At an odd prime the resulting system is connected. Each
perpendicular pair extends to one of these frames by integral Witt
extension and corrections on the complement. Any two vectors have
a common perpendicular unit vector. Indeed take the saturated
span of the two vectors in the lattice, of rank at most two.
Its perpendicular lattice reduces onto the residual perpendicular
space, which has nonsingular rank at least two. Represent one
there and lift smoothly.

On any two local frames the $6$ by $6$ array of values has constant
sum on the even permutation diagonals. Here the other factors,
if present, can be grouped into one factor with simultaneous
permutation of their frames. The array is a sum of a row function
and a column function. To see this, average over the even
permutations sending a given $i$ to $j$. Each other row uses each
other column with probability $1/5$. If $T$ is the array total
and $r_i,c_j$ are the row and column sums, the common diagonal
sum is
\[
                  h_{ij}+(T-r_i-c_j+h_{ij})/5.
\]
Along paths the mixed differences still vanish. Products of
connected frame systems are connected, since walks can be extended
by two or three steps. Thus on each product of components only
one factor can matter, because the sum of two nonconstant real
functions of independent variables takes at least three values.

At every odd prime the frames of square spinor norm already
contain the obstruction with halves in Theorem~\ref{thm:every}.
For clarity, on any four positions the reflection in the all-ones
vector gives a half-sum frame and has square spinor norm.
Coordinate sign changes and a column sign to restore determinant
give both parities. The pair condition holds on the individual
factor if the function depends on it alone, by taking perpendicular
pairs elsewhere. Consequently only the dyadic variable remains.
The odd factors are connected, so this gives one function on the
dyadic sphere, including all its components.

This function obeys the pair condition on all perpendicular pairs
and has sum one on all dyadic unit frames. For the last assertion,
average over integral rotations of square spinor norm. They act
transitively on the unit sphere by the corrections above. The
mean of the function is $1/6$ by the frame equation on the orbit
of the coordinate frame. The sum on a translate of any other
frame is at most one and has mean one. Local constancy gives
equality everywhere.

\subsection*{Four is enough}
Over $\Z_2$ two unit vectors of inner product $t\in4\Z_2$ cannot
both be selected. To see this take $a=2$, $b=t/2$ and use
\[
            x=(a,X,0),\quad y=(b,0,Y),\quad z=(1,0,0)
\]
in the same blocks $1,2,3$. Here $Q(X)=A=1-a^2$ and
$Q(Y)=B=1-b^2$. Take $X=(\sqrt{A-4},2)$ and
$Y=(\sqrt{B-h^2},h,0)$, where $h=0$ for $4\mid b$ and $h=2$
otherwise. Both radicands are one modulo eight. These pairs model every given pair by the integral
dyadic argument in \S\ref{sec:six}.

As before $z$ is forced. Seek $w=(0,U,V)$ of norm one with
$X\cdot U=a$, $Y\cdot V=b$. After centring the residual form has
diagonal $A,B,1$ using the two quarter turns and the final axis.
The remaining squared length is
\[
              1-a^2/A-b^2/B\equiv
              \begin{cases}5&4\mid b,\\1&4\nmid b\end{cases}
              \pmod8 .
\]
It is represented using the first or last diagonal entry.
The integral reflection in $z-w$ fixes $x,y$ and forces $w$,
a contradiction. In particular vectors agreeing modulo four
have equal values, by completing either one to a frame.

\subsection*{Counting}
There are two types of unit vector. A vector of the first type
has just one odd coordinate $i$. Its ray modulo four can be written
\[
        e_i+2\sum_{j\in T}e_j,\qquad
        T\subseteq\{1,\ldots,6\}\setminus\{i\},\quad |T|\text{ even}.
\]
All sixteen choices lift by the square criterion. Vectors of the
second type have five odd coordinates. The integral dyadic
reflection $C=I-J_6/3$, where $J_6$ has every entry one, exchanges
the types by complementing the odd support. No pair of opposite
types has inner product zero modulo four. Parity would require
that the first label be the unique even position of the second
vector. The entry there is $2\bmod4$ by the norm modulo eight,
and the other terms contribute zero modulo four in total.

In the first type a frame has one vector of each label. The
integral rotations preserving this type are transitive on it
by permutations and reflections congruent to the identity modulo
two. Indeed vectors agreeing modulo two can be matched up to sign
by a reflection in their half-sum or half-difference of odd norm.
Averaging the frame equation therefore shows that $16$ of the
$96$ classes are selected. Two selected classes $(i,T),(j,U)$
of distinct labels must have
\[
                     \mathbf1_{j\in T}\ne\mathbf1_{i\in U}
\]
by the preceding exclusion. Hence if $k$ labels occur, each
fixes $k-1$ bits on each of its own selected classes. At most
$k2^{5-k}$ classes can be selected for $k\le5$, and at most six
for $k=6$. Reaching sixteen leaves precisely the following choices.
\begin{enumerate}
\item Select an entire label.
\item Choose an unordered pair $i,j$ and a bit. Select the classes
of $i$ with this bit at $j$, and those of $j$ with the opposite
bit at $i$.
\end{enumerate}
Both rules work since orthogonal vectors of different labels
have equal corresponding bits. This gives
$6+2\binom62=36$ choices. A partition into six such classes
pairs some labels and leaves the rest single. A half-label
can be covered on its other half only by the complementary rule
on the same pair. The number of partitions is therefore
$1+15+45+15=76$. Both types can be treated independently, giving
the stated counts and extension property over $\Z_2$.
The counts persist over $R$ by density.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:unitcount}]
Choose $p$ with $R=\Z[1/p]\subseteq R_0$. Suppose $u$ is a unit
vector over $R_0$ and the dyadic rule obtained on $R$ assigns it
zero. Take a selected dyadic unit vector perpendicular to $u$.
It can be approximated at two by unit vectors over $R$ exactly
perpendicular to $u$. Apply the rank-five approximation of
Lemma~\ref{lem:eightpair} in $u^\perp$. At every odd prime
outside $p$, scale $u$ to a primitive vector there. Its integral
perpendicular lattice represents one by smooth lifting, even if
that primitive vector reduces to an isotropic vector.
The approximating vector is selected, so $u$ has value zero.

Every $u$ belongs to a basis over $R_0$. Use the single-vector
matching argument of \S\ref{sec:six}, imposing integrality only
outside $p$ and the finitely many additional primes in its
denominators. These primes are invertible in $R_0$ by B\'ezout.
On this basis the dyadic zeroes already determine the one.
Thus the two functions agree everywhere.
\end{proof}

\section{Directions of nonsquare norm in six dimensions}\label{sec:finalsix}

\begin{theorem}\label{thm:finalsix}
For any prime $p\equiv3\bmod4$, the directions over $R=\Z[1/p]$
in dimension six with representatives of squared lengths $1$
and $p$ have no KS colouring.
\end{theorem}
\begin{proof}
Suppose there is a colouring. Use Theorem~\ref{thm:unitcount}
on the unit vectors. Let $I$ denote the one or two active labels
of the first type, and $J$ the active labels of the second type
after applying $C$. For a selected vector $v$ of squared length
$p$ let $T$ be its odd support. Then
\begin{equation}\label{eq:must}
             |T|=3,\qquad I\subseteq T,\qquad T\cap J=\varnothing .
\end{equation}
Indeed $|T|\equiv3\bmod4$. If $i\in I$ lies outside $T$, choose
a selected first-type class of label $i$ perpendicular to $v$
modulo four. Its five bits have even sum, at most one bit has
a prescribed value, and the sum over $T$ must be $v_i/2$ modulo
two. These conditions are consistent because $T$ has size three.
Lift the class to a dyadic unit perpendicular to $v$. At level
$k\ge2$, a correction by $2^k h$ fixes the inner product modulo
$2^{k+1}$ and the norm modulo $2^{k+2}$ by two independent linear
conditions on $h$ modulo two. The initial norm already agrees
modulo eight. Approximate the lift by a unit over $R$ perpendicular
to $v$ as in the preceding proof. This contradicts selection of
$v$. For the second type apply the same dyadic calculation to
$Cv$, whose odd support is the complement of $T$, then transform
the dyadic unit back before approximating.

We next record the freedom to complete a prescribed vector.
For every four-set $D$ containing $T$ one can put $v$ in an
orthogonal basis over $R$ with four vectors of squared length
$p$ having as odd supports the four triples in $D$, and two unit
vectors with singleton supports outside $D$. To see this, start
with quaternion multiplication by an integral quaternion of norm
$p$ on $D$, and two axes. Its quaternion columns have precisely
these four supports by reduction modulo four. Match its column
of support $T$ to $v$ by a global integral isometry over $R$.
The argument of \S\ref{sec:six} applies. At two use a reflection
in the half-sum or half-difference of odd norm, with a sign change
if needed. It preserves every support. The complementary lattice
has diagonal $p,p,p,1,1$. Reflections of squared lengths in the
classes of $1,p,5$ with odd norms preserve supports, and swapping
the last two axes has spinor class two and preserves their
unordered supports. These corrections give either determinant
and every spinor class. At odd primes outside $p$ use integral
Witt extension, and use strong approximation on the rank-five
complement to stay in the prescribed dyadic congruence classes.

For any four-set $D$ containing $I$, the original quaternion
basis on $D$ must select one of its four triples, since the
outside axes have inactive labels. Hence $I$ and $J$ are
disjoint. Fix $j\in J$. Every $p$-vector with triple $T$ containing
$I$ and avoiding $j$ is forced. Indeed use its completion on
$D=T\cup\{j\}$. All the other triples contain $j$, so
\eqref{eq:must} excludes them. Finally choose four positions
containing $I$ and avoiding $j$. In their quaternion basis
at least two triples contain $I$, forcing two perpendicular
selections.
\end{proof}

\begin{corollary}\label{cor:basisonly}
For $d\ge6$ the criterion of Theorem~\ref{main:support} holds
even for the basis rule alone.
\end{corollary}
\begin{proof}
For an even support use the obstruction with halves, and for
$d\ge10$ use Theorem~\ref{main:ring}. For $p\equiv3\bmod4$ we
only need to justify the pair exclusions in
Theorem~\ref{thm:finalsix}. Unit pairs extend to bases by integral
matching in \S\ref{sec:six}, since for a perpendicular pair
the rational complement is the standard four-space, split at $p$.
For a unit perpendicular to a vector of squared length $p$,
take the unit to the last axis. In the other five positions
match the second vector to a column of quaternion multiplication
of norm $p$, padded by one zero. At two both vectors have three
odd entries, so the parity matching and corrections of
Lemma~\ref{lem:sevenpair} work. The complement with diagonal
$p,p,p,1$ represents spinor classes $1,p,2p,5$ by integral
reflections, using $1+4p$ for the last. At odd primes outside
$p$ both norms are units. The quaternary complement is isotropic
at $p$. Indeed its ternary subform is a multiple of the standard
three-square form. Apply the rank-four matching argument of
\S\ref{sec:six}. The comparison lies in an allowed basis, and
the last two forced triples already occur in the same basis.
Pad with axes as before.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:support}]
For $d=4,5$ the obstruction for even $N$ and the positive KS
answer for odd $N$ are due to Cortez, Morales and Reyes
\cite[Theorem~5 and Corollary~7]{CMR}. For the proper colouring
in dimension five label the coordinates by $\F_5$. Colour each
singleton odd support by its label and a triple missing $i,j$
by $(i+j)/2$. Triples with the same colour have disjoint missing
pairs, so they intersect oddly and contain the singleton of that
colour. The full support can take any colour. Restrict to four
positions by deleting a coordinate and its colour.

In dimensions six through nine the colouring for primes
$1\bmod4$ is the one in Theorem~\ref{thm:nine}. Use
Theorem~\ref{thm:finalsix} for any prime $3\bmod4$ and pad by axes
in higher dimension, always including the selected coordinate.
The even case again follows from \cite{CMR}. From dimension ten
use Corollary~\ref{cor:rings}.
\end{proof}

\section{All colourings in dimensions six through nine}\label{sec:partitions}

The distinction between a binary choice and a colour class matters
even on a sphere admitting as many colours as the dimension. In
dimension seven more than nine tenths of the binary choices cannot
occur as a colour class.

\begin{theorem}\label{thm:partitions}
Take unit vectors over $\Z_2$ or over any
$\Z\subsetneq R_0\subseteq\Q$ with $1/2\notin R_0$.
Alternatively take $S_d(N)$ with $N>1$ and every prime divisor
$1\bmod4$. In the last domain use column II if some prime divisor
is $5\bmod8$. Use column I in every other case.

Omit isolated rays. The first two counts are of KS colourings.
The next two are of partitions into $d$ colours, up to permutation.
\[
\begin{array}{crr@{\qquad}rr}
\toprule
&\multicolumn{2}{c}{\text{KS colourings}}&
\multicolumn{2}{c}{\text{Partitions}}\\
 d & \mathrm I&\mathrm {II}&\mathrm I&\mathrm {II}\\
\midrule
6&1296&630&4158720&200485\\
7&1225&105&6240&6240\\
8&240&240&27360&27360\\
9&270&270&1920&1920\\
\bottomrule
\end{array}
\]
Every KS colouring extends to a partition except for $1120$ of
the $1225$ in dimension seven, column I. All choices are determined
modulo four, and modulo two suffices in dimensions eight and nine.
The isolated rays are precisely those with all entries odd in
dimension nine. Each can take either binary value or any colour.
\end{theorem}

\subsection*{Why six coordinates suffice}
We begin with units over $R=\Z[1/p]$ for an odd prime $p$.
In dimensions seven to nine, take two unit vectors with inner
product in $4\Z_2$. They belong to a common six-dimensional
coordinate subspace after an orthogonal change over $R$.
Indeed, while the dimension is at least seven, find a perpendicular
unit vector and take it to the last axis. At two, either member
can be taken to an axis by reflection in its difference from an
axis at an even coordinate. The projection of the other is a
dyadic unit vector after rescaling by a square root. It too has
an even coordinate since it has at most eight positions and
one or five odd coordinates. Thus the dyadic complement is
standard. At an odd prime outside $p$ the perpendicular lattice
of the saturated span has nonsingular residual rank at least
$d-4$, so represents one by smooth lifting. Apply the rank-five
or higher approximation in Lemma~\ref{lem:eightpair} and prescribe
the dyadic vector close to a chosen axis in the complement.
In dimension nine it must have some even coordinate, as it is
perpendicular to a unit vector. The integral matching argument
of \S\ref{sec:six} takes it to an axis.

If both original rays were selected, the omitted axes would all
be unselected. Restriction to the six positions would then give a
KS colouring there, contrary to the exclusion modulo four of
\S\ref{sec:unitcount}. The same proof works directly over $\Z_2$.
A vector with some even coordinate belongs to a basis by the
single-vector matching argument. Thus rays agreeing modulo four
have equal values, by testing the remaining members of such a
basis. A vector with every coordinate odd cannot be perpendicular
to any unit vector since the latter has odd coordinate sum.
Among dimensions seven to nine this case occurs only in dimension nine.

Every nonisolated dyadic unit ray can be approximated by global
ones by strong approximation, correcting the local spinor norm
on the standard complement.

\subsection*{Counting within one parity frame}
A support is the set of odd positions, identified with its
characteristic vector $A$ over $\F_2$. Put $J=(1,\ldots,1)$.
Use all supports of size $1\bmod4$ other than $J$.
An ordered list of $d$ mutually orthogonal such supports will
be called a parity frame. It lifts to a dyadic frame. To see this,
a support of size five can be sent to a singleton by the reflection
$C$ of \S\ref{sec:unitcount} on its positions and one more.
Continue on the remaining positions. A support filling all the
remaining positions is impossible if another column remains.

Here is a direct way to obtain the full dyadic frame equations.
The dyadic integral group of proper rotations of square spinor
norm acts transitively on the nonisolated unit vectors, by
corrections on their complements. Each of its translates of
the axis frame is approximable over $R$. The assignment modulo
four therefore has mean $1/d$ on this orbit of rays. Any
dyadic unit frame has at most one selection by the exclusion
modulo four, and its sum under these rotations has mean one.
Local constancy gives equality throughout. This also proves
the assertion for $R_0$ by the approximation perpendicular to
one given vector used at the end of \S\ref{sec:unitcount}, with
complement of rank at least five. In this argument the dyadic
perpendicular unit is never isolated. An all-odd ray stays
isolated over each ring.

For each $A$ the signatures of the unit rays modulo four are
\begin{equation}\label{eq:signature}
  A+2u,\quad u\in\F_2^d/\langle A\rangle,\qquad
  (J+A)\cdot u=(1-|A|)/4\pmod2 .
\end{equation}
In an expression modulo four take the entries of $A$ in
$\{0,1\}$. The last equation gives the norm modulo eight, and
one can solve for any odd coordinate by the square criterion.
There are $2^{d-2}$ signatures over each support.

Fix a lifted parity frame. On its signatures conjugate by the
lifting matrix to the axis frame. The supports become singletons,
each with $d-1$ bits of even sum. Average over the integral
isometries congruent to the identity modulo two. They act
transitively within each support by half-sum or half-difference
reflections as in \S\ref{sec:unitcount}. The selected fractions
over the frame sum to one. If $k$ supports are used, each fixes
$k-1$ bits, since equal facing bits on two distinct labels would
give inner product zero modulo four. For $k<d$ this bounds the
sum by $k/2^{k-1}$ and for $k=d$ by $d/2^{d-2}$. Hence a frame
has either a full support or two half supports. In the latter
case the halves are cut out by their mutual bits.

In dimensions seven to nine any two perpendicular supports occur in a parity frame. As above,
take the first to an axis and work in the remaining positions,
where the other has size one or five and room for the reflection.
A half over $A$ with companion $B$ therefore fixes $B\cdot u$ in
\eqref{eq:signature}. Every other companion must define the same
linear functional on the space of differences, hence must be $B$
or $B+J+A$. In dimension eight the latter has even weight. In
dimension nine its weight is $3\bmod4$, since $A\cdot B=0$.
A unique companion is impossible. After taking $A,B$ to axes,
use $C$ on the second axis and five other positions avoiding
the first to obtain a frame through $A$ missing $B$.

\subsection*{The half supports in dimension seven}
Here both companions are possible. In the six positions remaining
after fixing $A$, a parity frame consists of the six axes or all
six complements. Indeed a singleton is perpendicular to just one
of the complements and that pair has no common neighbour in those
positions. Every half support therefore belongs to a triple
\[
                   A,\ B,\ J+A+B,\qquad A\cdot B=0 .
\]
All three supports occur as halves, and each pair prescribes
opposite facing bits in coordinates taking the pair to axes.
There are two consistent choices per triple. To check this take
the supports to $e_1,e_2,J+e_1+e_2$. Write the signatures as
$A+2u,B+2v,(J+A+B)+2w$. The three requirements are
\[
             u_2+v_1=1,\qquad u_2+w_1=1,\qquad v_1+w_2=1 .
\]
Here $w_1+w_2=1$ by \eqref{eq:signature}, as required.

Different triples in a selection have odd intersections across
them, as do the full supports with every other used support.
Otherwise the corresponding pair could be placed in one frame.
The total of the selected fractions is the number of supports
divided by $d$, by transitivity on nonisolated unit rays.
In dimensions seven, eight and nine these numbers are $4,8,15$.
Conversely any list of the stated form attaining this total
works. It excludes every perpendicular pair, and averaging
again gives sum one on each frame. Thus in dimension seven the
only possibilities are four full supports or two triples of
halves and a single full support.

\subsection*{Adding directions of other lengths}
Write $R_N=\Z[1/N]$. Each allowed direction has a representative
$v$ over $R_N$ of squarefree squared length $r$ supported on
the primes of $N$. It is unique up to sign. Its parity is the
same as that of its primitive representative. We treat $r>1$.
Every nonisolated such $v$ belongs to an allowed basis.
Indeed $r=a^2+b^2$ with integers $a,b$. Start with the two
perpendicular columns $(a,b),(-b,a)$ and axes elsewhere.
Match the first column to $v$ over $R_N$. At two match the
supports first by permutations and $C$, then use the half-sum
or half-difference reflection. The model complement has diagonal
$r,1,\ldots,1$ and permits both spinor and determinant corrections.
At odd primes outside $N$ the norm is a unit. Use the matching
argument in \S\ref{sec:six} with strong approximation away from
any prime dividing $N$, leaving the others dividing $N$ free.

A unit signature perpendicular to $v$ modulo four with support
different from the support of $v$ lifts to a unit perpendicular
to $v$, by the two independent digit corrections in
\S\ref{sec:finalsix}. Approximation in the perpendicular lattice
then gives such a unit over $R_N$ with that signature. Thus any
previously selected unit signature of this kind excludes $v$.
If $r\equiv1\bmod8$, divide by its dyadic square root. This
determines all choices, since each dyadic zero has a selected
perpendicular unit and each global basis has sum one. Dividing by
these roots gives the extension when all allowed primes are
$1\bmod8$.

For $r\equiv5\bmod8$, the last bit in \eqref{eq:signature} is
reversed. In any lifted parity frame, a vector at an inactive
support is still excluded. Indeed in axis coordinates a full
label can match its facing bit, and either half of a paired
label can do so at a third position. At a paired label, the
opposite half similarly excludes the wrong bit. These assertions
use only the freedom of the selected unit bits at each label.
In dimension seven no vector at a half support can now be
selected. In the coordinates of the above triple a vector over
$e_1$ would have to satisfy both
\[
     u_2+v_1=1,\qquad (u_2+1)+w_1=1,
\]
where the selected units have $v_1=w_1$. The other positions are
equivalent. Take a global unit basis containing a selected ray at a
half support and replace that ray and one inactive column by
the two-column construction of norm $r$. This leaves no selection.
Every full-support rule extends unchanged since it uses only
parities, and an allowed basis reduces to a parity frame.

In dimension six use $I,J'$ for the active labels of the two
types in \S\ref{sec:unitcount}, using $C$ to read the second.
If $i\in I\cap J'$, a norm-$r$ vector of singleton support $i$
is perpendicular modulo four to every unit of complementary
support. Its off-axis bits now have odd sum, while the other
vector has entry two at $i$ modulo four. Replacing a selected
column at $i$ and an inactive column in a unit basis gives the
same contradiction. Thus $I\cap J'=\varnothing$. Conversely,
for disjoint label sets use the original rule of each type,
reading the same facing bits even when their total changes.
Perpendicular vectors of one type have equal facing bits.
Across types even intersection would require a common label,
so no two selected vectors are perpendicular.

To verify the basis rule here, a parity frame in
dimension six is entirely of one type. Indeed the two opposite
supports which are perpendicular over $\F_2$ have no common
perpendicular support of odd size. Each frame therefore still
has one selection. All extensions just described are unique.
At each zero the unit exclusion applies, and a basis through
each nonisolated ray then forces every one.

\subsection*{Reproducing the counts}
We give the finite enumeration to specify the counts and the
extension assertion. For $d=7,8,9$ list the supports as integers
in increasing binary order. For full choices take all increasing
lists of $4,8,15$ supports respectively with every pair meeting
oddly. In dimension seven also form the $56$ unordered triples
above. For each pair of triples meeting oddly across the pair,
take every further support meeting all six oddly. This gives
$280$ lists and four choices of bits on each.
\[
\begin{array}{crrrr}
\toprule
 d &\text{Full choices}&\text{Mixed choices}&
 \text{Partitions per full choice}&\text{Per mixed choice}\\
\midrule
7&105&1120&416&0\\
8&240&0&912&\\
9&270&0&64&\\
\bottomrule
\end{array}
\]
To obtain the last columns fix each choice in turn. Cover the
least uncovered support by a remaining choice and recurse, counting
one when all are covered. A half must be completed by its
complementary half on the same triple, since disjoint affine
halves have the same defining linear functional. Whenever a
triple is half covered, branch first on completing the least
such triple. For each new triple there are two choices of bits.
Reject any overlap. Each partition through the prescribed choice
occurs once. Summing the resulting counts and dividing by $d$
gives the numbers in the theorem.

In dimension six the disjoint choices number
$6\cdot5+2\cdot6\cdot20+30\cdot12=630$. For each of the
$76^2$ pairs of partitions in \S\ref{sec:unitcount}, count
bijections between the two lists of six classes. In column I
all $6!$ work. In column II match the first unused class on
the left to each unused class on the right with disjoint labels,
then delete both and recurse. The empty lists contribute one.
Summed over the pairs this gives $200485$. Mark each matched
pair occurring in a completed bijection. All $630$ choices are
marked. This proves Theorem~\ref{thm:partitions}.

\subsection*{The three-dimensional question}
The case $p=5$ was already known \cite{CMR}. Theorem~\ref{prop:norm}
excludes every extension of the usual parity assignment in the
remaining progression. A general colouring could also vary on the
unit vectors with the same parity pattern.
\begin{question}
For which primes $p\equiv5\bmod24$ is $S_3(6p)$ uncolourable?
\end{question}

\end{document}